\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{164C68}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,pdfauthor={dawncx0825},pdftitle={A second proof of the negative answer to Erdos Problem 672}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}

\newcommand{\src}[1]{\href{https://github.com/dawncx0825/JSP-000546/blob/dd98d13275dcf6375532dc907b1ec586c449e864/lean/JSP546/#1.lean}{\texttt{\small #1}}}
\newcommand{\Erdos}{Erd\H{o}s}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\small\textsc{JSP-000546 \quad / \quad Mathematical supplement \quad / \quad Draft of 17 December 2026}}\par
\vspace{14pt}
{\LARGE\bfseries A second proof of the negative answer to\\[4pt] \Erdos{} Problem 672}\par
\vspace{10pt}
{\large dawncx0825}\par
{\small With assistance from OpenAI Codex}
\end{center}
\begin{abstract}
We prove that the product of four or more consecutive terms of a primitive
arithmetic progression of positive integers with positive common difference
cannot be a perfect power. We assign each prime to a term of largest valuation.
The assignment serves twice, first to bound the largest term by a spectral
inequality, then to determine all coefficients modulo powers. For cubes, two
apparently different short progressions lead to the same residue class on a
genus-two curve. We give a descent on polynomials of degree at most two for
that class. This paper presents the computer-assisted argument formalized in
Lean, with explicit finite tests and links to their proofs.
\end{abstract}

\section{The problem and the partition of cases}
\begin{theorem}\label{thm:main}
Let \(a,d,k,\ell\) be positive integers with \(\gcd(a,d)=1\), \(k\ge4\)
and \(\ell\ge2\). For every integer \(y\ge0\),
\[
 \prod_{i=0}^{k-1}(a+id)\ne y^\ell .
\]
\end{theorem}
The product is positive. Replacing the exponent by any prime factor and
raising \(y\) to the complementary factor reduces the proof to prime
\(\ell\). Put \(n=k-1\), \(X_i=a+id\), \(M=X_n\), \(H=\log M\) and
\(P=\prod_{i=0}^n X_i\). All logarithms are natural unless a base is shown.

The first paper~\cite{v1} applies an absolute spectral height inequality
and uses published length bounds to remove short progressions. Here we
apply the spectral inequality in the Beal development~\cite{OAI} and
derive the short cases directly, following~\cite{Lean}. The two arguments
share spectral methods. No conclusion of the first paper is needed.
The following table gives the lengths \(k\) left after each reduction.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Prime exponent & After Section~\ref{sec:long} & After Section~\ref{sec:weighted} & Remaining argument\\
\midrule
\(2\) & \(4\)--\(100\)& \(4\)--\(34\)& Section~\ref{sec:squares}\\
\(3\) & \(4\)--\(34\)& \(4\)--\(14\)& Sections~\ref{sec:cubes}--\ref{sec:descent}\\
\(5\) & \(4\)--\(34\)& \(4\)--\(11\)& Section~\ref{sec:high}\\
\(7\) & \(4\)--\(34\)& \(4\)--\(10\)& Section~\ref{sec:high}\\
\(\ge11\)& \(4\)--\(34\)& \(4\)--\(9\)& Section~\ref{sec:high}\\
\bottomrule
\end{tabular}
\end{center}
Monospaced module names link to the fixed Lean sources. We use the cited
spectral and Diophantine results as inputs. The finite calculations form
part of the proof. We describe the tests so they can also be implemented
without Lean.

\subsection{A prime and its largest valuation}
\begin{lemma}\label{lem:peak}
For each prime \(p\mid P\) choose \(t=t_p\) maximizing \(m_p=v_p(X_t)\).
Then
\[
 v_p(X_i)=v_p(|i-t|)\quad(i\ne t),\qquad
 v_p(P)-m_p=v_p(t!(n-t)!)\le v_p(n!).
\]
In particular \(\sum_{p\mid P}m_p\log p\ge n(H-\log n)\).
\end{lemma}
\begin{proof}
We have \(p\nmid d\). If \(v_p(|i-t|)>m_p\), the \(p^{m_p+1}\)
consecutive indices beginning at zero include an index where \(X_i\)
vanishes modulo \(p^{m_p+1}\), contradicting maximality. For a smaller
gap valuation use \(X_i-X_t=(i-t)d\), and for equality use maximality
again. The factorial identity follows by multiplication. Finally
\(X_i\ge iM/n\) for \(1\le i\le n\), so \(P\ge n!(M/n)^n\).
\end{proof}
If \(P\) is an \(\ell\)-th power, write \(X_i=c_i x_i^\ell\) with
\(c_i\) positive and \(\ell\)-th-power-free. For \(p>n\) the prime divides
at most one term and drops out of every coefficient. For \(p\le n\) choose
\(t_p\in\{0,\ldots,n+1\}\), using \(n+1\) for an absent prime. Set
\begin{equation}\label{eq:peak}
v_p(c_i)=
\begin{cases}
0&t_p=n+1,\\
[-v_p(t_p!(n-t_p)!)]_\ell&i=t_p,\\
[v_p(|i-t_p|)]_\ell&\text{otherwise}.
\end{cases}
\end{equation}
Here brackets mean least nonnegative residue. Thus at most \(k+1\)
choices per small prime suffice, even when maxima tie. Some choices need
not be realizable. See \src{PeakCoeffs}.

\section{Long progressions and a height bound}\label{sec:long}

Throughout this section let \(a,d\) be positive coprime integers,
\(n=k-1\), \(X_i=a+id\), \(P=\prod_{i=0}^n X_i\), \(M=X_n\) and
\(H=\log M\). All logarithms are natural. We use
\(m_p=\max_{0\le i\le n}v_p(X_i)\) and write \(i(p)=t_p\) for the chosen index when \(p\mid P\).
We shall prove the following proposition and then give a version for
smaller \(n\) at large height.

\begin{proposition}\label{prop:long}
The equation \(P=y^\ell\) has no solution in positive integers \(y\)
if \(\ell\ge3\) and \(n\ge34\), or if \(\ell=2\) and \(n\ge100\).
\end{proposition}

\subsection{Forcing a large prime}

Lemma~\ref{lem:peak} gives the estimates
\begin{equation}\label{eq:long-peaks}
 v_p(P)\le m_p+v_p(n!),\qquad
 \sum_p m_p\log p\ge n(H-\log n),\qquad m_p\log p\le H .
\end{equation}
Indeed, the factors other than the selected one contribute at most the
valuation of \(i(p)!(n-i(p))!\), and
\(P\ge n!(M/n)^n\) follows from \(X_i\ge iM/n\) for \(i\ge1\).
If \(P=y^\ell\), every prime \(p>n\) dividing \(P\) consequently
satisfies \(M\ge p^{m_p}\ge p^\ell\).

\begin{lemma}\label{lem:long-start}
Under the hypotheses on \(\ell,n\) in Proposition~\ref{prop:long},
\(P=y^\ell\) implies \(M^2>n^3\).
\end{lemma}
\begin{proof}
First suppose \(\ell\ge3\). By Bertrand's postulate there is a prime
\(n/2<p\le n\). If \(p\mid d\), then \(M>nd\ge p^2\).
Otherwise the progression meets zero modulo \(p\). Since
\(v_p(n!)=1\), \eqref{eq:long-peaks} gives \(m_p\ge\ell-1\ge2\).
Thus \(M\ge p^2>n^2/4\), which suffices since \(n>16\)
(\src{Bertrand}).

Now let \(\ell=2\), \(n\ge100\), and suppose \(M^2\le n^3\).
Put \(h=\lfloor n/2\rfloor\), \(t=\lfloor\sqrt M\rfloor\) and
\(L(t)=\operatorname{lcm}(1,\ldots,t)\). We claim
\begin{equation}\label{eq:long-square}
 y h!\mid n!L(t),\qquad
 S^2 P\le n!\, n\, 2^{n+4t}
 \quad\text{if } S\mid h!,\ S>0,\ \gcd(S,y)=1.
\end{equation}
For the divisibility, \(2v_p(y)\le m_p+v_p(n!)\) and
\(2v_p(h!)\le v_p(n!)\). Add these and use
\(\lfloor m_p/2\rfloor\le v_p(L(t))\), since \(p^{m_p}\le M\).
Write \(n!=(h!)^2D\), where \(D\) is \(\binom{2h}{h}\) or
\(n\binom{2h}{h}\), so \(D\le n2^n\). Both \(y\) and \(S\) divide
\(h!D L(t)\), hence so does their product. Squaring gives the asserted
bound using \(L(t)\le4^t\).

For completeness, the last estimate follows by induction from
\[
 L(t)\mid L(\lceil t/2\rceil)\binom{t}{\lfloor t/2\rfloor}
 \qquad(t\ge2).
\]
Each prime power in \((\lceil t/2\rceil,t]\) contributes one to the
valuation of the binomial coefficient by the factorial formula.
The coefficient is at most \(2^{t-1}\), by Pascal's rule and the row
sum for \(t-1\). This proves the induction, including odd \(t\).
See \src{SquareDivisibility}, \src{LcmBound} and \src{SquareProgression}.

We shall use the following three bounds for \(n\,2^{n+4t}\).
\[
\begin{array}{c|c|c|c}
\text{condition} & \text{bound on }t & (b,v) & \text{strict upper bound}\\ \hline
 M<5n &40t\le9n &(4,20)&4^n\\
 M<6n &4t\le n &(5,21)&5^n\\
 M^2\le n^3 &3t\le n &(6,25)&6^n
\end{array}
\]
The second column follows
by squaring or taking fourth powers and using \(n\ge100\).
We have \(n^{10}<2^n\) by induction from \(100\), since
\((101/100)^{10}<2\). Thus the tenth power of \(n\,2^{n+4t}\)
is less than \(2^{11n+40t}\le 2^{vn}\le b^{10n}\)
(\src{SquareNumeric}). Taking \(S=1\) in \eqref{eq:long-square} and
using \(P\ge n!(M/n)^n\) rules out, in order, \(M\ge6n\),
\(5n\le M<6n\), and \(4n\le M<5n\).

It remains that \(M<4n\), so \(d\le3\). For \(d=3\) take
\(S=3^{\lfloor n/6\rfloor}\). This divides \(h!\) and is coprime to
\(y\), since \(3\nmid a\). But
\[
 S^2P\ge n!\,3^{n+2\lfloor n/6\rfloor}\ge n!\,4^n
\]
by \(4^{10}\le3^{13}\) and \(20\lfloor n/6\rfloor\ge3n\), a
contradiction. For \(d=2\) all terms are odd and \(a=M-2n<M/2\).
A prime in \((M/2,M]\) is odd and occurs as a term with total
valuation one. The same argument for \(d=1\) applies when \(a\le n+1\),
since then \(a\le\lfloor M/2\rfloor+1\). Otherwise \(a>n\) and
\[
 P\ge n(n+1)\cdots(2n)=n!\,n\binom{2n}{n}>n!\,4^n .
\]
The last inequality holds at \(n=4\) and the ratio
\(n\binom{2n}{n}/4^n\) increases. This contradicts
\eqref{eq:long-square} and finishes the square case
(\src{Consecutive}, \src{SquareProgression}).
\end{proof}

\begin{lemma}\label{lem:long-double}
In the same ranges, \(P=y^\ell\) implies \(H\ge\ell\log(2n)\).
\end{lemma}
\begin{proof}
Write \(\pi(x)\) for the number of primes up to \(x\). We use
\[
 \pi(n)\le n/3,\quad \pi(2n)<2n/3\quad(n\ge34),
 \qquad \pi(2n)<n/2\quad(n\ge100).
\]
For a short verification let \(C(r)\) count \(0\le i<r\) coprime to
\(210\). We have \(C(210)=48\) and \(4C(r)\le r+2\) for \(0\le r<210\),
by starting with \(C(0)=0\) and adding one at each step from \(r\) to
\(r+1\) with \(\gcd(r,210)=1\). Periodicity extends the inequality to
all \(r\). Thus \(\pi(x)\le4+C(x+1)\) for integer \(x\), which gives
\(\pi(x)<x/3\) for \(x\ge68\). Direct counting gives \(3\pi(x)\le x\)
for \(34\le x<68\) and \(\pi(209)=46\). For \(x\ge210\) use
\(\pi(x)\le46+C(x+1-210)<x/4\), which proves the remaining estimate
(\src{PiBound}, \src{Bertrand}).

By \eqref{eq:long-peaks} the number of distinct primes in \(P\)
is at least \(n(1-\log n/H)>n/3\) by Lemma~\ref{lem:long-start}.
Hence a prime \(p>n\) divides \(P\), giving \(H\ge\ell\log n\).
Apply the count again. There are now at least \(n(1-1/\ell)\)
primes, more than \(\pi(2n)\) in either range. A divisor \(p>2n\)
gives the claim (\src{Double}).
\end{proof}

\subsection{A rational form of the spectral inequality}

The following is the specialization of the spectral inequality
in~\cite{OAI} used below. Its Lean name is
\texttt{OAI.NumberTheory.Beal.\allowbreak Spectral.inequality}. No power hypothesis is needed in this subsection.
Call a prime \emph{active} if \(m_p\ge2\), and denote the finite set of
these primes by \(\mathcal P\). For \(T>1\) write
\[
 R=2(1-1/T),\qquad
 \mathcal H(T)=\frac{T\log T}{T-1}-\log(T-1),\qquad
 \Gamma_0=\gamma+\log(2\pi),
\]
where \(\gamma\) is Euler's constant. For each \(p\in\mathcal P\) choose
\(w_p\ge0\), and put \(c_p=m_p\log p\), \(d_p=(m_p-1)\log p\) and
\begin{equation}\label{eq:long-psi}
 \psi_p=\int_1^T
 \min\left\{w_p,\frac{2c_p}{v}-w_p,\frac{d_p}{v}\right\}
 \frac{dv}{v}.
\end{equation}

\begin{lemma}\label{lem:long-spectral}
Let \(A\) be a nonsingular rational two by two matrix with first row
\((a,d)\). Set \(C=A^{\mathsf t}A\), \(E=\sqrt{\det C}\) and
\[
 \alpha_i=(-i,1),\quad
 V_i=\frac{\alpha_i\operatorname{adj}(C)\alpha_i^{\mathsf t}}{E},
 \qquad \sigma_i=\tfrac12\log V_i .
\]
If
\[
 W=\sum_{p\in\mathcal P} w_p>R+2\max_{0\le i\le n} W_i,\qquad
 W_i=\sum_{\substack{p\in\mathcal P\\ i(p)=i}}w_p ,
\]
then
\begin{equation}\label{eq:long-spec}
 \sum_{p\in\mathcal P}(\psi_p-w_p\sigma_{i(p)})
 \le R\left(\tfrac12\log E+\log T+\mathcal H(T)-\Gamma_0\right).
\end{equation}
\end{lemma}
\begin{proof}
Take a totally complex Galois number field over \(\Q\), for example
\(\Q(\sqrt{-1})\). Let \(N\) run through positive multiples of a common
denominator of \(A\). The integral point is \(x=N(a,d)\), and the matrix
of rows is \(NA\) followed by two zero rows. Every Galois conjugate of
\(x\) occupies the same first row. Use the band \([1,T)\), with width
\(R/2\) and logarithmic length \(\log T\). The normalized finite place
weights above each rational prime sum to one. We make identical choices
at all places above that prime.

Here are the local checks (\src{Fits}). A flag consists of two rows
\(\alpha,\beta\) of determinant one and three parameters \(w,c,d'\).
Its pivot is \(\det(x,\beta)\) and its slope is
\(z=\det(\alpha,x)/\det(x,\beta)\), with determinants of rows.
Above \(p\in\mathcal P\) use \(\alpha=\alpha_{i(p)}\), \(\beta=(-1,0)\)
and \(w_p,c_p,d_p\). The pivot is \(Nd\ne0\) and the slope is
\(-X_{i(p)}/d\), of valuation \(m_p\) since \(p\nmid d\).

More explicitly the local condition requires
\(\lvert z\rvert_p\le e^{-c}\) and
\(\lvert Dz\rvert_p\le e^{-d'}\) for every approximate derivation in
the spectral theorem. Such maps from the algebraic closure of
\(\Q_p\) to its completion satisfy
\[
 \begin{aligned}
 |D(u+v)-Du-Dv|_p&\le\max(|u|_p,|v|_p),\\
 |D(uv)-uDv-vDu|_p&\le |u|_p|v|_p .
 \end{aligned}
\]
The product rule at \(1\) gives \(|D1|_p\le1\). The addition rule
then bounds \(D\) on integers by one, including negative integers
by applying it to a sum equal to zero. Applying the product rule to
\(qv\) for \(q\in\Q\) with \(qv\in\Z\) and \(p\nmid v\), \(v\in\Z\),
gives \(|Dq|_p\le1\). Induction on \(m\ge1\) with the product rule gives
\(|D(p^m)|_p\le p^{1-m}\), hence
\(|D(p^mq)|_p\le p^{1-m}\) for every such \(q\). This proves the
required bounds. At other primes use all three parameters zero and
the identity basis if \(p\nmid a\), or the rows \((0,1),(-1,0)\)
if \(p\mid a\). Their slopes \(d/a\) or \(-a/d\) are \(p\)-integral
and their pivots are nonzero.

Stability asks for a uniform lower bound strictly above \(R/2\)
for the signed half-sum of weights against each nonzero vector \(z'\)
over the field. A weight receives a minus sign precisely when
\(\det(\alpha,z')=0\). Since the lines generated by distinct
\(\alpha_i\) are distinct even over this field, the signed half-sum
is at least \(W/2-\max_i W_i>R/2\) (\src{Stable}, \src{Transfer}).
Only finitely many flags have nonzero parameters.

At every complex embedding the metric is
\(\Xi_N=I+N^2 C\). The finite-place correction at \(p\) is
\(-\log\max(|Na|_p,|Nd|_p)=v_p(N)\log p\), summing to \(\log N\).
With
\[
 S_i(B)=\tfrac14\log\det B+
          \tfrac12\log(\alpha_i B^{-1}\alpha_i^{\mathsf t})
\]
for positive definite \(B\), the bound in \cite{OAI} therefore reads
\begin{multline*}
 \sum_{p\in\mathcal P}\bigl(\psi_p-w_p S_{i(p)}(\Xi_N)\bigr)+R\log N\\
 \le \frac R2\left(\tfrac12\log\det\Xi_N+
             2\log T+2\mathcal H(T)-2\Gamma_0\right).
\end{multline*}
Indeed the band correction called \(\theta\) in that theorem equals
\((\mathcal H(T)-\Gamma_0)/2\). Now \(S_i\) is invariant under positive
scalar multiplication, and \(\Xi_N/N^2\to C\). Thus
\(S_i(\Xi_N)\to S_i(C)=\sigma_i\) and
\(\tfrac12\log\det\Xi_N-2\log N\to\log E\).
Subtract \(R\log N\) before passing to the limit in the finite sum.
This gives \eqref{eq:long-spec}. The two matrices used in this proof
and its weighted variant are treated in \src{Xi}, \src{Padding},
\src{SpectralLimit} and \src{SharpXi}.
\end{proof}

\begin{lemma}\label{lem:long-integral}
For \(m=m_p\ge2\), \(u=\log p\), and a real number \(\sigma\), choose
\[
 w=w_p=e^{-\sigma/2}\sqrt{m^2-1}\,u/\sqrt T .
\]
Then \(\psi_p-w\sigma\ge2w-2mu/T\).
\end{lemma}
\begin{proof}
The minimum in \eqref{eq:long-psi} equals \(w\) up to
\(v_1=(m-1)u/w\), then \((m-1)u/v\) up to \(v_2=(m+1)u/w\), then
\(2mu/v-w\). Extend the interval of integration, if necessary, to
\([L,U]\) with \(L=\min(1,v_1)\), \(U=\max(T,v_2)\).
Direct integration gives
\[
 w\log\frac{v_1v_2}{LU}+2w-\frac{2mu}{U}.
\]
The integrals added on the left and right are at most
\(w\log(1/L)\) and \(2mu(1/T-1/U)-w\log(U/T)\), respectively,
by the definition of the minimum. Subtraction gives the desired
bound since \(v_1v_2=Te^\sigma\). Equality holds if both breakpoints
are in \([1,T]\). The Lean proofs use the cyclic gain estimate of
\cite{OAI} after the substitution \(v=Tz\)
(\src{Integral}, \src{SharpProof}).
\end{proof}

\subsection{The comparison at length \(n+1\)}

For the rest of this section suppose \(P=y^\ell\), \(\ell\ge2\),
and \(n\ge19\). Put
\[
 s=\sqrt n,\quad b=n/2,\quad T=4s,\quad
 w_p=\frac{\sqrt{m_p^2-1}\log p}{2s}\quad(p\in\mathcal P).
\]
Thus \(R=2-1/(2s)\). We retain the notation \(W,W_i\) from
Lemma~\ref{lem:long-spectral}. Use the matrix
\[
 A=\begin{pmatrix}a&d\\-a-2bd&a/b+d\end{pmatrix}.
\]
Its second row was chosen so that direct multiplication gives
\[
 C=E\begin{pmatrix}2b&-1\\-1&1/b\end{pmatrix},\qquad
 E=\frac{(a+bd)^2+(bd)^2}{b}\le\frac{M^2}{b},\qquad
 V_i=b+\frac{(i-b)^2}{b}.
\]
Write \(G=\sum_{p\in\mathcal P}(\psi_p-w_p\sigma_{i(p)})\).
Whenever \(W>R+2\max_i W_i\), \eqref{eq:long-spec} gives
\begin{equation}\label{eq:long-upper}
 \frac{G}{R}\le H+\tfrac52\log2+\mathcal H(4s)-\Gamma_0
 <\begin{cases}H-0.47& (n\ge34),\\ H& (19\le n<34).\end{cases}
\end{equation}
Here are elementary checks on the constants (\src{Arch}, \src{LargeScalar}).
We use \(0.69314<\log2<0.69315\) and \(1.09861<\log3<1.09862\).
For example these follow by summing the first ten terms of
\(2\sum_{h\ge0}z^{2h+1}/(2h+1)\), with \(z=(x-1)/(x+1)\) for
\(x=2,3\), and bounding the tail by \(2z^{21}/(21(1-z^2))\).
Then
\begin{align*}
 \gamma&>\sum_{i=1}^{63}1/i-\log64>4.728-6\log2>0.569,\\
 \log(2\pi)&>\log6+1-6/6.28>1.835 .
\end{align*}
Also \(\mathcal H(q)\le(1+\log q)/(q-1)\).
Using \(\log q\le\log24+q/24-1\) and \(\log24<3.18\) shows that
\(\mathcal H(q)<0.19\) for \(q\ge23\) and \(<0.30\) for \(q\ge17\).
These bounds imply \eqref{eq:long-upper}.

For the lower estimate define
\begin{align*}
 \vartheta(n)&=\sum_{p\le n}\log p,&
 B_0&=n(H-\log n)-\vartheta(n),\\
 A_i&=\sum_{\substack{p\in\mathcal P\\i(p)=i}}m_p\log p,&
 B&=\sum_{i=0}^n A_i .
\end{align*}
We have \(\vartheta(n)\le n\log4\le1.4n\) by the bound for \(L(n)\).
Only primes up to \(n\) can have \(m_p=1\), so \(B\ge B_0\)
by \eqref{eq:long-peaks}. Since the selected prime powers at index
\(i\) have product dividing \(X_i\), we have \(A_i\le H\). Hence
\begin{equation}\label{eq:long-stable}
 W_i\le H/(2s),\qquad W\ge0.433 B/s
\end{equation}
by \(\sqrt{m^2-1}\ge0.866m\) for \(m\ge2\) (\src{Active}).

Let \(f(m)=\sqrt{m^2-1}-m/2\). For either choice
\[
 (j,c)=(3,0.44)\ \text{if }\ell\ge3,\qquad
 (j,c)=(2,0.366)\ \text{if }\ell\ge2,
\]
we have
\begin{equation}\label{eq:long-score}
 \sum_{p\in\mathcal P} f(m_p)\log p\ge cB_0 .
\end{equation}
Indeed \(f(m)/m\) is increasing for \(m\ge2\) and exceeds \(c\)
at \(m=j\). For \(j=3\) any prime with \(m_p=2\) satisfies
\(p\le n\) and \(f(2)>0.44(2-1)\). Thus relative to the full sum
of \(c\,m_p\log p\), the loss from primes with \(1\le m_p<j\)
is at most \(c\vartheta(n)\) in total (\src{BridgeMass}).

The dependence of the fee on position gives a further contribution.
Put \(u_i=(i/n)(1-i/n)\). Lemma~\ref{lem:long-integral} with
\(\sigma=\log s\) gives
\[
 \psi_p-w_p\log s\ge f(m_p)\log p/s,\qquad
 \log s-\sigma_i=-\tfrac12\log(1-2u_i)\ge u_i .
\]
The second estimate uses \(V_i=n(1-2u_i)\).
Since \(0\le u_i\le1/4\), we may bound the loss from each deficit
\(H-A_i\) by a quarter of that deficit, obtaining
\begin{equation}\label{eq:long-savings}
 \sum_{i=0}^n u_iA_i
 \ge H\sum_{i=0}^n u_i-\tfrac14\sum_{i=0}^n(H-A_i)
 = H\frac{n^2-1}{6n}-\frac{(n+1)H-B}{4}.
\end{equation}
Combining these estimates (\src{Savings}, \src{Gain}) gives
\begin{align}
 sG&\ge cB_0+0.433\sum_i u_iA_i \notag\\
 &\ge(c+0.433/4)B_0
 -0.433nH\left(\frac1{12}+\frac1{4n}+\frac1{6n^2}\right).
 \label{eq:long-lower}
\end{align}

\subsection{Closing the long ranges}

\begin{proof}[Proof of Proposition~\ref{prop:long}]
Choose \(j=3\) for \(\ell\ge3\) and \(j=2\) for squares.
Lemma~\ref{lem:long-double} gives \(H\ge j\log(2n)>8\).
In particular \(B_0\ge n(H/2-1.4)>0.3nH\). By
\eqref{eq:long-stable}, using \(s\ge5\),
\[
 W-2\max_i W_i\ge(0.433\cdot0.3s-1/s)H>2>R.
\]
So \eqref{eq:long-upper} gives \(G<R(H-0.47)\).
To compare with \eqref{eq:long-lower}, take
\[
 (\alpha,U)=
 \begin{cases}
 (0.548,0.508)& j=3,\\
 (0.474,0.436)& j=2.
 \end{cases}
\]
In both ranges \(\alpha\le c+0.433/4\) and
\(0.433(1/12+1/(4n)+1/(6n^2))\le\alpha-U\), by substitution at
the smallest allowed \(n\). Therefore
\[
 R(H-0.47)>G\ge UsH-\frac{\alpha}{s}(n\log n+\vartheta(n)).
\]
If \(\vartheta(n)\le\lambda n\), then, since \(Us>2>R\) and
\(H\ge j\log(2n)\), it follows that
\begin{equation}\label{eq:long-impossible}\begin{aligned}
 F(s)&=V(s)\log(2n)+\alpha s(\log2-\lambda)+0.47R<0,\\
 V(s)&=(jU-\alpha)s-2j+\frac{j}{2s}.
\end{aligned}
\end{equation}

For clarity we give the rational comparisons used to rule this out
(\src{BridgeFinal}). In addition to \(\lambda=1.4\) we use \(0.82\)
on \(34\le n\le39\) and \(0.95\) on \(100\le n\le124\).
To verify the two local bounds, write \(P_b'=\prod_{p\le b}p\).
The following small integer tests give \((P_b')^{10}\le2^e\)
and \(0.694e\le10\lambda a'\) on each indicated interval \([a',b]\).
\[
\begin{array}{c|rrrrrr}
 a' &34&37&100&107&109&113\\
 b  &36&39&106&108&112&124\\
 e  &380&430&1350&1410&1480&1545
\end{array}
\]
They suffice since \(\log 2<0.694\).

In the next table \(r\le s\) and \(z\) satisfies
\(V(r)\log(2n)\ge V(r)z\). In the first row \(V(r)<0\) and
\(2n\le2^7\), while in the other rows \(V(r)>0\) and respectively
\(2n\ge2^6,\,2\cdot3^4,\,3^5\). Define
\[
 D=jU-\alpha-\frac{j}{2r^2},\qquad
 F_0=V(r)z+\alpha r(0.69-\lambda)+0.47(2-1/(2r)).
\]
Direct rational substitution gives the strict lower bounds in the last
two columns and \(D>0\) throughout.
\[
\begin{array}{c|c|c|r|r|r|r}
 j& n&\lambda&r&z& F_0>&4D+\alpha(0.69-\lambda)>\\ \hline
 3&34\text{--}39&0.82&5.83&5&0.221&3.65\\
 3&\ge40&1.4&6.32&4&0.066&3.36\\
 2&100\text{--}124&0.95&10&5&0.084&1.42\\
 2&\ge125&1.4&11.18&5.45&0.094&1.22
\end{array}
\]
By convexity of \(1/s\), \(V(s)\ge V(r)+D(s-r)\).
Using \(\log(2n)>4\) and \(R\ge2-1/(2r)\) now gives
\[
 F(s)\ge F_0+\bigl(4D+\alpha(0.69-\lambda)\bigr)(s-r)>0 .
\]
This contradicts \eqref{eq:long-impossible} in all four rows.
The formal conclusion is in \src{Long} and \src{Large}.
\end{proof}

\subsection{A second estimate for bounded lengths}

\begin{corollary}\label{cor:long-height}
If \(P=y^\ell\) for some \(\ell\ge2\), then
\[
 H<\begin{cases}
 190 & n=19,\\
 100 & 20\le n\le33,\\
 24 & 34\le n\le99 .
 \end{cases}
\]
\end{corollary}
\begin{proof}
Suppose one of these bounds fails. Since \(19\le n\le99\) and
\(H\ge24\), we have \(\log n+1.4\le H/2\), whence
\(B\ge B_0\ge nH/2\). By \eqref{eq:long-stable},
\[
 W-2\max_i W_i\ge(0.433s/2-1/s)H>2 .
\]
Thus \eqref{eq:long-upper} gives \(G<RH\). We use \(c=0.366\)
and improve \eqref{eq:long-lower} by taking the tangent at \(u=1/6\),
\[
 -\tfrac12\log(1-2u)\ge
 \tfrac32 u+\tfrac12\log(3/2)-\tfrac14
 \ge 1.5u-0.048 .
\]
First use the nonnegativity of \(\log s-\sigma_i\) to replace
\(sw_p\) multiplying that difference by \(0.433 m_p\log p\).
Only then use the tangent, which can be negative. With
\eqref{eq:long-score} and \eqref{eq:long-savings} this gives
\begin{align*}
 sG&\ge0.366B_0+0.6495\sum_i u_i A_i-0.020784B\\
 &\ge0.507591B_0-0.6495H\left(\frac n{12}+\frac14+\frac1{6n}\right),
\end{align*}
since \(0.6495/4-0.020784>0\).

Here are details of the last numerical step (\src{LargeScalar},
\src{LargeGain}). Put
\[
 K(n)=0.507591n-0.6495\left(\frac n{12}+\frac14+\frac1{6n}\right).
\]
The tangent \(\log n\le2+n/20\) follows from
\(\log(n/20)\le n/20-1\) and \(\log20<3\), the latter by
\(2\log20\le4\log2+3\log3+400/432-1\).
Thus to obtain \(sG\ge(2s-0.5)H=sRH\), it suffices to check
\begin{equation}\label{eq:long-tangent}
 (K(n)-2\sqrt n+0.5)H\ge0.507591 n(3.4+n/20).
\end{equation}
At \(n=19\) use \(\sqrt{19}<4.359\). The coefficient of \(H\)
is positive and at \(H=190\) the difference exceeds \(1.70\).
For \(n\ge20\) we have \(K(n)\ge0.445n\) by dividing by \(n\)
and checking \(n=20\). Use the bounds \(2\sqrt n\le \mu n+\nu\)
from the following table, valid since \(\nu\ge1/\mu\).
Here \(H_*\) is a lower bound for \(H\).
\[
\begin{array}{c|c|c|c|c}
\text{interval}&H_*&\mu&\nu&\text{endpoint lower bounds}\\\hline
 {[20,99]}&100&0.224&4.465&0.83,\ 1371\\
 {[34,99]}&24&0.172&5.82&7.07,\ 101
\end{array}
\]
The last column bounds from below the values of
\[
 ((0.445-\mu)n-\nu+0.5)H_*-0.507591 n(3.4+n/20).
\]
This is a concave quadratic, so positivity at the endpoints suffices.
The coefficient of \(H_*\) is positive on each interval, so increasing
\(H_*\) to \(H\) preserves the inequality. This proves
\eqref{eq:long-tangent}, contradicting \(G<RH\).
\end{proof}

\section{Weighted bounds on a suffix}\label{sec:weighted}
A short suffix allows the cost of each small prime to be estimated at
each possible peak. We temporarily use \(L\) for the original final
index and \(n\) for the final index in the suffix. The weights \(c_i\)
below are real numbers, local to this section.

Let the original progression be \(a_0,a_0+d,\ldots,a_0+Ld\), where
\(a_0,d\) are positive integers, \(\gcd(a_0,d)=1\) and \(L\le N\).
Take the suffix of length \(n+1\) starting at \(a=a_0+(L-n)d\), where
\(n\le L\). Write \(X_i=a+id\) for \(0\le i\le n\), and set \(M=X_n\),
\(H=\log M\), \(x=a/M\) and \(s=\sqrt n\).

Suppose the original product is an \(\ell\)-th power. For squares take
\(j=2\) and \(n\ge34\). For \(\ell\ge3\) take \(j=3\) and \(n\ge9\).
If a prime \(p>N\) divides a suffix term, then \(p\nmid d\) by
coprimality. If it divided two distinct terms of the original progression,
it would divide a positive index difference at most \(L\le N\). Thus the
suffix term carries the entire positive valuation of the product at \(p\),
which is a multiple of \(\ell\). In particular its valuation is at least
\(j\). This is the only power condition used below. See
\src{SharpSuffix} and
\src{OddHeight}.

\subsection{The local and global estimates}

As in the spectral comparison for long progressions, the spectral input is
given by Lemma~\ref{lem:long-spectral}. For this
variant put \(b=n/4\). Take the two rows
\[
 (a,d), \qquad (-2a-5bd,a/b+2d)
\]
scaled by a common multiple of \(4n\) tending to infinity, with two zero
dummy rows. Their unscaled Gram matrix is
\[
 E\begin{pmatrix}5b&-2\\ -2&1/b\end{pmatrix},
 \qquad E=((a+2bd)^2+(bd)^2)/b.
\]
The nonzero flags use the basis \((-i,1),(-1,0)\). The
limiting fee for this flag is
\[
 \sigma_i=\tfrac12\log V_i,\qquad V_i=b+(i-2b)^2/b.
\]
Since \(V_i\ge n/4>1\), the fee is positive. The integral padding and the limit of the spectral inequality are proved
in \src{SharpXi}.

Let \(p\) be a prime in the suffix, \(m=\max_i v_p(X_i)\) and \(t\) any
index attaining it. The prime is active precisely when \(m\ge2\). Take the
band \([1,3s)\) and put
\[
 c_i=\tfrac13 e^{-\sigma_i/2}\sqrt{3s},\qquad
 w_p=c_t\sqrt{m^2-1}\log p/s
\]
for active primes. The cost parameters are \(m\log p,(m-1)\log p\).
In particular \(9c_i^4 V_i=n\), and \(1/2\le c_i\le1\). Lemma~\ref{lem:long-integral} with \(T=3s\) gives
\[
 s(\psi_p-w_p\sigma_t)\ge2s w_p-\tfrac23 m\log p.
\]

Choose integers \(W_i\ge0\), put \(z_i=W_i/1000\), and require
\[
 z_i+2/3\le\begin{cases}
 \sqrt3 c_i &j=2,\\
 (2\sqrt8/3)c_i &j=3.
 \end{cases}
\]
Taking fourth powers gives an integer test. For active primes write \(r=m\) except when
\(j=3,m=2\), when we put \(r=1\). Then
\[
 z_t r\log p\le 2s w_p-\tfrac23 m\log p.
\]
The exceptional case follows from
\((2\sqrt3-2\sqrt8/3)c_t\ge2/3\). Also \(z_t\le2\), so for \(j=3\)
we have \((4/3)z_t r\log p\le 2s w_p\).

For each \(p\le N\) require the integer upper bound
\[
 D_p\ge \max_{0\le t\le n}
 \left(W_t+\sum_{0\le i\le n,i\ne t}W_i v_p(|i-t|)\right).
\]
Each nonpeak valuation is bounded by the valuation of the gap. The term
\(W_t\) pays for the peak when \(m=1\) or for a single unit at the peak
in the exceptional case. Thus
\[
 \sum_{p\text{ active}} z_t r\log p
 \ge \sum_{i=1}^n z_i\bigl(H-(1-x)\log(n/i)\bigr)
 - \sum_{p\le N}(D_p/1000)\log p.
\]
Here we used the concavity of the logarithm on
\(X_i/M=x+(1-x)i/n\).

\subsection{Closing the inequalities}

Put \(A=.90\) for \(j=2,n\ge34\) and \(A=.77\) for \(j=3,n\ge9\).
The certificate requires the right side of the last display to be at
least
\[
 (2s-2/3)(H-A+x)
\]
for all \(H\ge H_0\), \(0\le x\le1\). Since both sides are affine, it
suffices to check the coefficient of \(H\) and the two endpoints at
\(H=H_0\). In the square case \(H_0=\log 10500\). In the odd case
take \(H_0\ge8\).

For stability, all flags on the same line together weigh at most \(H/s\),
since \(c_t\le1\) and the corresponding prime powers divide \(X_t\).
The inequalities just proved give the lower bound
\[
 \sum w_p\ge (1-1/(3s))(H-A+x)
 \begin{cases}1 &j=2,\\ 4/3 &j=3.\end{cases}
\]
This exceeds \(2(1-1/(3s))+2H/s\) for the stated ranges, by clearing
denominators and using \(s\ge5\) or \(s\ge3\), respectively, and \(H\ge8\).

Finally \(E\le 5(M+a)^2/(4n)\). With \(Q=3s\) and
\(\mathcal H(Q)=Q\log Q/(Q-1)-\log(Q-1)\), the limiting archimedean
bound divided by \(2(1-1/Q)\) is at most
\[
 H+x+\tfrac12\log(5/4)+\log 3+\mathcal H(Q)-\gamma-\log(2\pi)
 < H-A+x.
\]
Indeed \(\mathcal H(Q)<.25\) for \(Q\ge17\) and
\(\mathcal H(Q)<.4\) for \(Q\ge9\), while
\(\gamma+\log(2\pi)>2.404\). Multiplication by \(2s-2/3\)
contradicts the certified lower bound.
\subsection{Reconstructing the seventeen certificates}
For squares take \((n,N)=(34,36),(37,42),(43,49),(50,64),(65,99)\).
For odd exponents use the following table with \(H_0=e\log 2\).
\[
\begin{array}{c|rrrrrrrrrrrr}
 n&9&10&11&12&13&14&15&16&17&18&19&23\\
 N&9&10&11&12&13&14&15&16&17&18&22&33\\
 e&49&28&24&19&18&16&15&15&15&15&15&15
\end{array}
\]
For each row the conclusion is \(H<H_0\) whenever \(n\le L\le N\).
Choose \(W_i\) maximal subject to
\[
 A_1(3W_i+2000)^4(n^2+4(2i-n)^2)\le4n^2\,3000^4 A_2,
\]
where \((A_1,A_2)=(1,1)\) for squares and \((27^2,32^2)\) otherwise.
In the latter case reset \(W_0=0\), since we omitted the first term
in the lower bound. Take \(D_p\) equal to the maximum specified above.
Define \(\rho(b,a)\) to be the bit length of
\(\lfloor b^{100}/a^{100}\rfloor\), for \(b\ge a>0\). Thus
\(\log(b/a)\le\rho(b,a)\delta\) for \(\delta=(\log 2)/100\). Put
\[
 C=\lceil1000(2\sqrt n-2/3)\rceil,\quad S=\sum_{i=1}^n W_i,\quad
 B=\sum_{i=1}^n W_i\rho(n,i),\quad Q_0=\sum_{p\le N}D_p\rho(p,1).
\]
For squares put \((r,u,v)=(1335,129,15)\), otherwise
\((r,u,v)=(100e,111,34)\). The seventeen rows satisfy
\[
 S\ge C,\qquad rC+B+Q_0\le rS+uC,\qquad
 (r+v)C+Q_0\le rS .
\]
These suffice since \(H_0\ge r\delta\),
\(u\delta\le A\), and \(v\delta\ge1-A\). In particular
\(10500^{100}\ge 2^{1335}\). See \src{SharpCheck}, \src{SharpTables},
\src{OddCheck}, \src{OddTables} and the accompanying integer check.

\subsection{How much can the small primes contribute?}
Return to \(n=k-1\) for the entire progression.
\begin{proposition}\label{prop:oddlimits}
There is no square product for \(34\le n\le99\). If \(P=y^\ell\)
with \(\ell\) an odd prime and \(9\le n\le33\), then
\[
 (\ell=3,\ n\le13)\quad\text{or}\quad
 (\ell=5,\ n\le10)\quad\text{or}\quad(\ell=7,\ n=9).
\]
\end{proposition}
\begin{proof}
Suppose \(M\le B\) and \(\ell\ge L\). Here \(L\) denotes a lower bound
on the exponent. For each prime form
\(e_p=v_p(n!)+\lfloor\log_p B\rfloor\), an upper bound on \(v_p(P)\)
by Lemma~\ref{lem:peak}. Replace \(e_p\) by zero if \(e_p<L\).
For squares round down to a multiple of two. In the row \(n=14,L=3\)
we treat only \(\ell=3\) and round down to a multiple of three.
Let \(C(B)\) be the product of \(p\) raised to the resulting exponents
for primes up to \(101\) for squares and \(37\) otherwise.
This bounds \(P\) from above. Indeed the next prime, \(103\) or \(41\),
exceeds \(n\) and its \(L\)-th power exceeds the last endpoint
in the appropriate row below. When \(d=2\) the factor for \(2\)
can be omitted, giving \(C_{\rm odd}(B)\).

Each row lists the successive upper endpoints \(B\) of consecutive
integer intervals \([b,B]\) starting at one. They cover every possible
\(M\) by the preceding height bounds.
\begin{center}\small
\begin{tabular}{@{}ccl@{}}
\toprule
\(n\)&\(L\)& Upper endpoints\\
\midrule
\(34\)--\(99\)&2&\(242,840,3720,6888,9408,10200,10500\)\\
9&11&\(2186,48828124,1792160394036,116490258898218,2^{49}-1\)\\
10&7&\(3124,4194303,2^{28}-1\)\\
\(11\)--\(14\)&5&\(342,14640,1419856,6436342,2^{24}-1\)\\
14&3&\(168,2400,24388,65535\)\\
\(15\)--\(33\)&3&\(120,288,1330,12166,29790,32767\)\\
\bottomrule
\end{tabular}
\end{center}
For each \(n,L\) the two initial checks and the test for each interval are
\[
 C(3n)<(n+2)^{n+1},\qquad C_{\rm odd}(3n)<n!\,2^n,\qquad
 n^n C(B)<n!\max(3n+1,b)^n.
\]
These integer comparisons are obtained by summing
\(\lfloor n/p^i\rfloor\) for \(1\le i\le6\) and counting powers of
\(p\) up to \(B\) (\src{CapacityRows}, \src{OddCapRows}).

The third test contradicts \(P\ge n!(M/n)^n\) if \(M>3n\).
For \(M\le3n\) we have \(d=1\) or \(2\). For \(d=2\) use
\(P\ge n!\,2^n\). For \(d=1\) use \(P\ge(n+2)^{n+1}\) if
\(a\ge n+2\). Otherwise Bertrand's postulate gives a prime
\(M/2<p\le M\), which occurs exactly once in the product since
\(a\le n+1\) implies \(p\ge a\). Taking the remaining odd primes gives
the stated alternatives (\src{Capacity}, \src{OddCapacity},
\src{ThirdCheckpoint}).
\end{proof}

\section{Short products that are squares}\label{sec:squares}

\begin{proposition}\label{prop:squares}
If $a,d$ are coprime positive integers and $4\le k\le34$, then
$\prod_{i=0}^{k-1}(a+id)$ is not a square.
\end{proposition}

We write $n=k-1$, $X_i=a+id$, $M=X_n$ and $H=\log M$.
Suppose throughout this section that the product is a square.
For a positive integer $u$ let $\operatorname{sf}(u)$ denote the unique
squarefree integer $c$ such that $u=cx^2$ for some integer $x$.
Put $c_i=\operatorname{sf}(X_i)$. As in Lemma~\ref{lem:peak} and
\eqref{eq:peak},
\begin{equation}\label{eq:sq-support}
 c_i\mid\prod_{p\le\max(i,n-i)}p,\qquad
 \gcd(c_i,c_j)\mid |i-j|,\qquad \prod_{i=0}^n c_i\text{ is a square},
\end{equation}
where the first product is over primes. Indeed, a prime with odd
valuation at $i$ has odd valuation at another index $j$. Any common
divisor of the two terms divides $i-j$, since it is coprime to $d$.
This also explains why the support bound improves near the centre.

\subsection{Four and five terms}

We use Euler's four-term theorem in its product form. For $a,d>0$
with $\gcd(a,d)=1$, the integer $a(a+d)(a+2d)(a+3d)$ cannot be a
square. The formal proof by Piscitelli \cite{Piscitelli} is included in the
formal development and invoked in \src{Four}. Its starting identity is
\[
 a(a+d)(a+2d)(a+3d)+d^4=(a^2+3ad+d^2)^2.
\]
Writing the right side as $U^2$ and the product as $y^2$ gives
$(U-y)(U+y)=d^4$ with $\gcd(U,y)=1$. For odd $d$ the two factors
are coprime fourth powers. For even $d$, $U-d^2$ and $U+d^2$ are
coprime odd squares. The formal proof carries out the reductions
and the descent excluding four distinct squares in arithmetic progression.
We will also apply the product theorem to consecutive subblocks,
since $\gcd(X_j,d)=1$ for every $j$.

For $k=5$ choose the direction so that the five terms, in order, are
$x,u,v,w,t$ with $3\nmid x$. Such an endpoint exists since the two
endpoints have gcd dividing $4$. By \eqref{eq:sq-support}, $x$ is a
square or twice a square. If $x$ is odd it is a square.
Otherwise $d$ is odd and $u,w$ are odd. Their squarefree
parts divide $6$, and $3\nmid w$ since $w\equiv x\bmod 3$. Thus
$w\equiv1\bmod 8$. Since $u-w=\pm2d$ and $u$ is a square or three
times a square, we get $u\equiv3\bmod 8$. The middle term has
squarefree part dividing $2$, so
\[
 v\bmod 8\in\{0,1,2,4\},\qquad 2v=u+w\equiv4\pmod 8.
\]
Hence $v\equiv2\bmod 8$ and $x=2u-v\equiv4\bmod 8$, excluding
twice a square. In both cases $x$ is a square. Removing it leaves a
square product of four consecutive terms, a contradiction
(\src{Five}, \src{FiveSquare}).

\subsection{Determining the coefficients for six through twenty terms}

For $m\ge2$ write
\[
 R_m(c)=\{cx^2\bmod m:0\le x<m\}.
\]
A necessary test on any subset of positions is that there be
$\alpha,\delta\bmod m$ with $\gcd(\alpha,\delta,m)=1$ and
$\alpha+i\delta\bmod m\in R_m(c_i)$ at all selected positions.
The same pair must work at every selected position for that modulus.

\begin{lemma}\label{lem:sq-profile}
For $6\le k\le20$, up to reversal, the coefficient list is
\[
 \bigl(\operatorname{sf}(n!),\operatorname{sf}(1),
          \operatorname{sf}(2),\ldots,\operatorname{sf}(n)\bigr).
\]
\end{lemma}
\begin{proof}
The following finite calculation gives the lemma. The last column
specifies an additional test on the completed list.
\[
\begin{array}{c|c|c|c}
 k&\text{allowable }c_i&m&\text{additional modulus}\\ \hline
 6,7&c_i\mid30&8&\text{none}\\
 8,\ldots,11&c_i\mid210&24&\text{none}\\
 12,\ldots,20&\text{first condition of \eqref{eq:sq-support}}&24&9
\end{array}
\]
For each of the $m^2$ pairs $(\alpha,\delta)$ discard those failing
the gcd condition. At each position, list all allowable divisors $c$
for which $\alpha+i\delta\bmod m\in R_m(c)$. For example,
$R_{24}(1)=\{0,1,4,9,12,16\}$, so this list can be obtained by six
multiplications per divisor. Traverse the lists recursively, rejecting
a new coefficient if its gcd with an earlier choice fails the gap
condition in \eqref{eq:sq-support}. Visit the indices in increasing
order for $k\le11$ and from the centre outwards for $k\ge12$.
For each completed list, require that its product $V$ satisfy
$\lfloor\sqrt V\rfloor^2=V$, and discard lists beginning with four
ones by the four-term theorem. Where indicated, require a successful
test modulo $9$, allowing a fresh pair of residues.

For each length there are exactly two distinct lists left, the
displayed list and its reverse. The checks for $k\le11$ are
in \src{SmallSquare}, \src{MediumSquare} and \src{Eleven}.
For the last row, \src{TightCore} verifies coverage of the divisor
tables, \src{TightSieve} proves that the genuine list reaches a leaf,
and \src{Tight12} through \src{Tight20} verify the comparisons.
Indeed the actual residues of $a,d$ always witness the local tests,
and \eqref{eq:sq-support} guarantees that every genuine choice remains
available (\src{TightCoeffs}).
\end{proof}

\subsection{A simultaneous descent for six through nineteen terms}

Read the progression in the direction given by Lemma~\ref{lem:sq-profile},
writing its terms as $E+iD$, where $D=d$ or $-d$.
Set $K=\operatorname{sf}(n!)$. We have $E=Kx^2$ with $x>0$, and
for $1\le i\le n$ there are positive rationals $y_i$ with
\[
 y_i^2=\frac{E+iD}{i}=D+\frac{Kx^2}{i}.
\]
We use the following table. The final column lists the local moduli
used in the descent.
\[
\begin{array}{c|r|c|c|r|r|l}
 k&K&(i,j,l)&\lambda&A&B&\text{moduli}\\ \hline
 6&30&(1,3,5)&1/2&1&6&8\\
 7&5&(2,4,5)&2&1&6&8\\
 8&35&(3,4,6)&6&105&210&3,5,8\\
 9,10&70&(1,5,7)&1/2&1&15&3,8\\
 11&7&(2,4,7)&2&3&10&3,8\\
 12&77&(3,7,9)&3&22&154&3,7,8\\
 13&231&(4,11,12)&2&7&154&3,7,8\\
 14&3003&(3,7,11)&1/2&39&182&3,7,8,11\\
 15&858&(1,11,13)&1/2&3&198&3,5,8\\
 16,17&1430&(11,13,15)&3/2&33&78&3,5,8\\
 18&24310&(5,11,17)&1/2&195&858&3,5,8,11,13\\
 19&12155&(11,13,17)&1&220&390&3,5,8,11
\end{array}
\]
Each row satisfies
\[
 A=\lambda^2K(1/j-1/l),\qquad B=\lambda^2K(1/i-1/l).
\]
Starting with $(y_l,x/\lambda,y_j,y_i)$ and clearing denominators
therefore gives integers $q,t,r,s\ge0$, $t>0$, with
\begin{equation}\label{eq:sq-pair}
 q^2+At^2=r^2,\qquad q^2+Bt^2=s^2.
\end{equation}
This step treats either direction identically since the $D$ terms cancel
(\src{SixSeven}, \src{EightTen}, \src{Eleven}, \src{TwelveNineteen}).

\begin{lemma}\label{lem:sq-descent}
For every row of the table, \eqref{eq:sq-pair} has no solution in
nonnegative integers with $t>0$.
\end{lemma}
\begin{proof}
Choose a solution with least positive $t$. Then $\gcd(q,t)=1$,
since a common factor divides $r,s$ as well. For each pair $(A,B)$
in the table there is no $v\in\{0,1,4\}$ for which both $v+A$ and
$v+B$ are squares modulo $8$. Thus $t=2m$ is even. Now $q,r,s$ are
odd and each is coprime to $m$. Put $C=B-A$ and
\[
 u=(r+q)/2,\qquad v=(r-q)/2,\qquad w=(s-r)/2,\qquad z=u+v+w.
\]
All are positive, and the three differences of squares give
\begin{equation}\label{eq:sq-split}
 uv=Am^2,\qquad wz=Cm^2,\qquad (u+w)(v+w)=Bm^2.
\end{equation}
In each product the sum of the two factors is $r$ or $s$, hence
coprime to $m$.

If $UV=Nm^2$ and $\gcd(U+V,m)=1$, then for some $g\mid N$
we have $U=gX^2$, $V=(N/g)Y^2$. Indeed, $e=\gcd(U,V)$ is coprime
to $m$, so $e^2\mid N$. In the coprime pair $U/e,V/e$, assign
each prime power of $N/e^2$ to the member divisible by that prime.
The remaining factors are squares. Multiplying both coefficients
by $e$ gives the required splitting. This argument allows arbitrary
square factors in $N$.

Apply the splitting to \eqref{eq:sq-split}. The coefficients of
$u,v,w,z,u+w,v+w$ respectively are
\[
 g,\quad A/g,\quad f,\quad C/f,\quad j',\quad B/j',
 \qquad g\mid A,\quad f\mid C,\quad j'\mid B.
\]
We claim that
\begin{equation}\label{eq:sq-side}
 g=C/f=j'\qquad\text{or}\qquad A/g=C/f=B/j'.
\end{equation}
Here is a full finite test of the claim. Loop over the three divisor
sets. For each listed modulus $p$, loop over
\[
 (\bar u,\bar v,\bar w)\in R_p(g)\times R_p(A/g)\times R_p(f).
\]
Test membership of $\bar u+\bar v+\bar w$, $\bar u+\bar w$,
$\bar v+\bar w$ in $R_p(C/f)$, $R_p(j')$, $R_p(B/j')$ respectively,
reducing all sums modulo $p$. For $p=8$ require $\bar u+\bar v$ to
be odd. For odd $p$ with $p^2\nmid A$, disallow
$\bar u=\bar v=0$, since $p\mid u,v$ would imply $p\nmid m$
and $p^2\mid A$. Retain the divisor triple if for each modulus
there is at least one successful residue triple. In table order
the numbers of retained divisor triples are
\[
 2,\ 2,\ 4,\ 2,\ 2,\ 4,\ 2,\ 4,\ 2,\ 2,\ 2,\ 2,
\]
and all satisfy \eqref{eq:sq-side}. This is the test in \src{Grid}
and \src{GridCases} for $k\ge12$. The smaller cases use
\src{SixStep}, \src{EightRows} and \src{PairTest}. For $k=8$ the
code requires $u+v\not\equiv0$ modulo $3$ and $5$, which follows
also from $uv=105m^2$ and the exclusion of simultaneous zeros.

By \eqref{eq:sq-side} we may interchange $u,v$ so that $u,u+w,z$
are all the same coefficient times squares. Consequently
\[
 Q^2=u(u+w),\qquad R^2=uz,\qquad S^2=(u+w)z
\]
define integer squares. But $R^2-Q^2=uv=Am^2$ and
$S^2-Q^2=(u+w)(v+w)=Bm^2$, contradicting minimality since
$0<m=t/2<t$. The descent is verified in \src{SixDescent},
\src{Eight}, \src{PairDescent} and \src{GridDescent}.
\end{proof}

\subsection{Eleven consecutive terms in the centre}

For $21\le k\le34$ we retain just the positions $L,\ldots,L+10$
with $L=\lfloor(k-11)/2\rfloor$. Their distances from the ends are
bounded respectively by $11+i$ and $22-i$ at position $L+i$.
This permits one calculation for the entire range of $k$.

\begin{lemma}\label{lem:sq-center}
In one of the two directions the selected block has the form
$X+iD$, $0\le i\le10$, with $D=\pm d$ and
\begin{equation}\label{eq:sq-center}
 (b+ih)(X+iD)=r_i^2\quad(0\le i\le10),\qquad
 (b,h)\in\{(0,1),(1,1),\ldots,(12,1),(1,2)\}
\end{equation}
for integers $r_i$.
\end{lemma}
\begin{proof}
Write $v_i=c_{L+i}$. Use the same traversal modulo $24$ as in
Lemma~\ref{lem:sq-profile}, now with positions
$5,4,6,3,7,2,8,1,9,0,10$. At $i$ use all divisors of the product
of primes up to $\max(11+i,22-i)$ and check the pairwise gcd
conditions. We impose no square condition on the product of these
eleven coefficients, since factors outside the block may contribute
to its squarefree part.

For each $m\in\{5,7,9,11,13\}$ maintain a set of pairs modulo $m$,
initially all pairs. Each time $v_i$ is chosen, intersect this set
with
\[
 \{(\alpha,\delta):\gcd(\alpha,\delta,m)=1,\
                (\alpha+i\delta)\bmod m\in R_m(v_i)\}.
\]
Abandon a branch if any intersection is empty. For reproducibility,
the sets are stored as integers, with the bit at $m\alpha+\delta$
representing $(\alpha,\delta)$. To verify coverage of a stored set,
loop over $0\le i\le10$ and $v_i,\delta,x\bmod m$ and check the bit at
$\alpha=(v_ix^2-i\delta)\bmod m$ whenever the pair is primitive.
Thus a genuine pair $(X_L,d)\bmod m$ cannot be lost.

This gives 538 distinct complete lists. For each one, either all
$v_i$ are $1$, or for one of the two orders and one of the fourteen
pairs $(b,h)$ in \eqref{eq:sq-center} each $(b+ih)v_i$ in that
order is a square. This last check uses the integer square root,
including zero. The all-ones case contradicts the four-term theorem
on the first four positions of the block. Multiplying by the squares
$X_{L+i}/v_i$ in the corresponding order proves the assertion.
The bit tests and traversal are in \src{CenterMask} and
\src{CenterCore}. The $24$ initial values of $\alpha$ are covered
by \src{CenterCheck0} through \src{CenterCheck5}, with the implication
for the original block proved in \src{CenterSound} and \src{CenterCases}.
\end{proof}

\subsection{Forcing a large determinant}

Write $\Delta=hX-bD$ in \eqref{eq:sq-center}. If an odd prime $p$
does not divide $\Delta$, put $z=D/\Delta\bmod p$. Then for
$t_i=b+ih$ we have in the field of $p$ elements
\[
 t_i(1+t_i z)=\frac{h}{\Delta}\,r_i^2.
\]
In particular the nonzero values of
\[
 F_p(t_i,z)=\bigl(t_i(1+t_i z)\bigr)^{(p-1)/2}\bmod p
\]
are all equal. Call $p$ forcing for $(b,h)$ if for each $0\le z<p$
the eleven values contain two distinct nonzero residues. Every such
$p$ divides $\Delta$. This remains true for $\Delta=0$, though
the product of the primes then gives no lower bound.

Here are sufficient finite checks. In each row take the product of
the distinct forcing primes in the indicated interval. The lower
bound applies separately to each pair $(b,h)$.
\[
\begin{array}{c|c|c}
 (b,h)&\text{prime interval}&\text{product at least}\\ \hline
 (0,1)&11\le p\le197&2^{146}\\
 (0,1)&23\le p\le233&2^{138}\\
 (b,1),\ 1\le b\le12&5\le p\le157&2^{151}\\
 (1,2)&5\le p\le157&2^{151}
\end{array}
\]
These bounds can be reproduced by trial division for primality,
modular exponentiation for all $z$ and $i$, and integer multiplication.
The certificates in \src{Force}, \src{Force20} and \src{CenterRows}
use sufficient subsets of these primes. For the first two rows the
index $i=0$ contributes zero. The values at $1,2$ cannot both be
zero, so it suffices to compare the other nonzero values with the
first nonzero one of these two. In the last two rows the certificate
uses the first two indices and declines to certify a prime if both
values vanish for some $z$. The implication from the tests to
divisibility is proved in \src{Force} and \src{CenterForce}.

\paragraph{Twenty terms.}
By Lemma~\ref{lem:sq-profile}, $E=230945x^2$ and $i(E+iD)$ is
a square for $1\le i\le10$. Take $(X,b,h)=(E,0,1)$, so that
$\Delta=E$. The primes of the second row are coprime to
$230945=5\cdot11\cdot13\cdot17\cdot19$ and therefore divide $x$.
Consequently $M\ge x^2\ge2^{276}$ and $H\ge190$. This is the
reason to use the coefficient at the endpoint as well as the ten
neighbouring terms (\src{Twenty}).

\paragraph{Twenty-one through thirty-four terms.}
Use Lemma~\ref{lem:sq-center}. In reverse order $\Delta>0$.
In forward order $X=a+Ld$ with $L\ge4$, so $\Delta>0$ also for
$(b,h)=(1,2)$. If $h=1$ and $\Delta=0$ then $a=(b-L)d$.
Coprimality gives $d=1$ and $a\le12-L\le8$. By Bertrand's postulate
there is a prime in $((a+n)/2,a+n]$. This prime lies in the block
and has valuation exactly one in its product, a contradiction
(\src{Bertrand}).

Thus $\Delta\ne0$. If $b=0$, the first row gives
$M\ge X\ge2^{146}$. Otherwise
\[
 2^{151}\le|\Delta|\le hX+b|D|\le16M .
\]
Either bound gives $H\ge100$ (\src{CenterBridge}).

Finally, the large-height estimate of Section~\ref{sec:long}
(\src{LargeGain}) excludes a square product both for $n=19$ with
$H\ge190$ and for $20\le n\le33$ with $H\ge100$. Together with
the descent and the first two lengths this proves
Proposition~\ref{prop:squares} (\src{Twenty}, \src{CenterExclusion}).

\section{Short progressions with prime exponent at least five}\label{sec:high}

We retain $n=k-1$, $X_i=a+id$ and $M=X_n$, with $a,d$ positive
and coprime. Throughout this section $\ell\ge5$ is prime and
$\prod_{i=0}^n X_i$ is assumed to be an $\ell$th power.
We first bound the height of a suitably chosen interior term.
For $6\le k\le11$ a congruence test then reduces the problem to
two types of coefficient vectors. Both can be ruled out using
only six positions and the height bound.

\subsection{A cyclic inequality with exceptional primes}

We give the precise specialization of the cyclic estimate of
\cite{OAI} used here. Write $v_p$ for the valuation with $v_p(p)=1$.
All decimals in the inequalities below are rational numbers.

\begin{lemma}\label{lem:high-cyclic}
Let $T,U,V,C$ be positive integers with $T+U=V$ and $\gcd(U,V)=1$.
Use either row of the table
\[
\begin{array}{c|c|c|c}
 D&m&\lambda&E\\ \hline
 4&5&0.56758&2.020\\
 6&7&0.4548&3.002
\end{array}
\]
and assume that every positive $v_p(T)$ is at least $m$.
For $p\nmid C$ assume that every positive valuation of $U$ or $V$
at $p$ is at least $D$. Then
\begin{equation}\label{eq:high-cyclic}
 \lambda\log T\le
 \max\{9,\log(U^{2/D}+V^{2/D})\}+E+(1-1/D)\log C .
\end{equation}
\end{lemma}

\begin{proof}
We recall the singleton case of \texttt{Fiber.bound} in
\texttt{Beal/Cyclic/FiberGlobal} of \cite{OAI}, with its global
hypothesis supplied by \texttt{global\_of\_spectral},
\texttt{Spectral.inequality} and \texttt{localBridge}.
For the two fibers used here its numerical data are
\[
\begin{array}{c|ccc|c}
 D&\rho&m_0&b&w\\ \hline
 4&21/8&4&5/6&(1+2^{-1/4})/2\\
 6&31/8&3&2/3&((4/3)^{-1/8}+12^{-1/8})/2
\end{array}
\]
and the parameter conditions are
\[
 m\ge m_0,\qquad \lambda\le b(1-1/m),\qquad
 \lambda\le \frac{2}{\rho-1}
       \left(w\sqrt{\rho(1-m^{-2})}-1\right).
\]
The last right hand side exceeds $0.567589$ and $0.454817$,
respectively. Put
\[
 \beta(\rho)=2\log\rho+
  2\left(\frac{\rho\log\rho}{\rho-1}-\log(\rho-1)\right)-4.83,
 \qquad
 E_D=\log D+\max\{0,\log D+\beta(\rho)\}.
\]
Here the two contributions outside the maximum in the singleton
expense sum to $\log D$. In both rows $E_D\le E$ by
\texttt{FiberNumbers} of \cite{OAI}. The parameters $m,\lambda$
above are checked in \src{CyclicHeight}.

For clarity, the local hypotheses of the cited theorem can be
expressed using approximate derivations. At each $p$ let
$\partial:\overline{\Q_p}\to\mathbb C_p$ range over maps satisfying
\[
\begin{aligned}
 |\partial(x+y)-\partial x-\partial y|_p
     &\le \max(|x|_p,|y|_p),\\
 |\partial(xy)-x\partial y-y\partial x|_p&\le |xy|_p .
\end{aligned}
\]
We extend $v_p$ to $\mathbb C_p$ with $v_p(0)=+\infty$.
Take the singleton pair $(V,U)$. Its ratio is rational and hence
Galois invariant, and the two entries are nonzero and distinct.
Write $t=v_p(V-U)$ and take finitely supported numbers $\tau_p\ge0$.
For each $p$ the theorem requires
\[
\begin{aligned}
 &\min\{v_p(U),v_p(V)\}=0,\qquad t=0\ \text{or}\ t\ge m,\\
 &v_p(\partial(V-U))\ge t-1,\\
 &v_p(\partial W)\ge
   \max\{x-1,x-\tau_p-x/D\},\qquad x=v_p(W),\quad W=U,V .
\end{aligned}
\]
Under these hypotheses the gain $g_p=\lambda t-\tau_p$ is
admissible, and the singleton theorem gives
\[
 \sum_p g_p\log p
 \le \max\{9,\log(V^{2/D}+U^{2/D})\}+E_D .
\]
The maximum is an admissible archimedean bound at every embedding
since the entries are positive rational integers.

For a positive integer $W$ we have
$v_p(\partial W)\ge\max(0,v_p(W)-1)$. Indeed the product rule at
$1\cdot1$ gives $|\partial 1|_p\le1$, so the addition rule gives
$|\partial W|_p\le1$. For $x=v_p(W)>0$, the product rule applied to
$p(W/p)$ gives the other bound by induction on $x$. This deals with $V-U=T$
and the first bound on each of $U,V$. Choose
$\tau_p=(1-1/D)v_p(C)$. If $x>0$, then $\tau_p+x/D\ge1$,
by $x\ge D$ for $p\nmid C$ and $x\ge1$ for $p\mid C$.
For $x=0$ the bound $v_p(\partial W)\ge0$ suffices.
The remaining hypotheses follow from coprimality and the assumption
on $T$. Summing gives \eqref{eq:high-cyclic}.
\end{proof}

Suppose also that $U\le3T$, so $V\le4T$. Write $s=2/D$,
$R=E+(1-1/D)\log C$. Since $\lambda>s$, we have $T<2^N$ whenever
\[
 \lambda N\log2>9+R,\qquad
 (\lambda-s)N\log2>\log(3^s+4^s)+R.
\]
Indeed, for $\log T\ge N\log2$ both branches of
\eqref{eq:high-cyclic} would be too small. The following table
gives lower bounds on the differences of the two sides, in order.
\[
\begin{array}{cc|r|rr}
 C&D&N&\text{first}&\text{second}\\ \hline
 6 &4&100&26.97&0.0035\\
 6 &6&67 &7.62 &0.0374\\
 30&4&126&35.99&0.0143\\
 30&6&83 &11.32&0.0433
\end{array}
\]
The strict inequalities are checked in \src{CyclicHeight} and
\src{Cyclic30}. They can also be verified by bracketing the
radicals between consecutive multiples of $10^{-9}$ by powering,
and evaluating logarithms after reduction by powers of $2$ to
$1\le x\le2$. For $z=(x-1)/(x+1)$ the error in
$2\sum_{r=0}^{11}z^{2r+1}/(2r+1)$ is at most
$2z^{25}/(25(1-z^2))$.

\subsection{Choosing the interior term}

A prime dividing both $X_i$ and $X_j$ divides $i-j$ by primitivity.
Thus if a prime divisor of $X_i$ occurs at no other position its
valuation in $X_i$ is a multiple of $\ell$. We shall choose an
interior $i$ for which $T=X_i$ is odd and all its prime divisors
have this property. We take $U=X_h$, $V=2X_{(i+h)/2}$ with
$|h-i|=2$. Then $T+U=V$, $U$ is odd, and $U,V$ are coprime
because consecutive terms are coprime. Moreover $U\le3T$, $d<T$
and $M\le nT$. Use the fiber $D=4$ if $\ell=5$ and $D=6$
otherwise.

\paragraph{Four and five terms.}
For $k=4$, if $X_1$ is odd take $(i,h)=(1,3)$, and otherwise
take $(2,0)$. In the latter case $X_2$ is odd since consecutive
terms are coprime. All gaps from $i$ are at most two.
For $k=5$, take $(i,h)=(2,4)$ when $X_2$ is odd. Otherwise
$X_1,X_3$ are odd and at most one is divisible by $3$.
Choose $i$ among these two indices with $3\nmid X_i$ and take
$h=4-i$. The largest gap from such an $i$ is three.
In every case the required isolation holds at $i$, and every prime
outside $6$ occurs at most once in the progression. We have
$3^\ell\le T$ since $T>1$ is an odd $\ell$th power. Using $C=6$
above, and $3^{43}>2^{67}$, gives
\begin{equation}\label{eq:high-short}
 \ell\le 42,\qquad d<L_\ell,\quad M<nL_\ell,\qquad
 L_\ell=\begin{cases}2^{100}&\ell=5,\\2^{67}&\ell\ge7.\end{cases}
\end{equation}
See \src{FourLocal}, \src{FourHeight} and \src{FiveHeight}.

\paragraph{Six through nine terms.}
Now $5\le n\le8$. We can choose $i$ so that $X_i$ is coprime
to $6$ and neither $5$ nor $7$ can divide both $X_i$ and another
term. The following are the candidate indices, all giving odd terms
because $d$ is odd whenever $a$ is even.
\[
\begin{array}{c|cccc}
 &n=5&n=6&n=7&n=8\\ \hline
 a\ \text{odd}&2,4&2,4&2,4,6&2,4,6\\
 a\ \text{even}&1,3&1,3,5&1,3,5&1,3,5,7
\end{array}
\]
In each two-element set the largest gap from either index to
any position is at most four, and $3$ excludes at most one
candidate. For a three-element set the largest gap is at most six,
and $3$ and $5$ each exclude at most one candidate.
For the four-element set the only two candidates that can both
be hit by $3$ are $1,7$. If this happens, $7$ cannot recur at
$3$ or $5$, and at most one of these two indices is hit by $5$.
Otherwise $3,5,7$ together exclude at most three candidates.
This proves the assertion, since primes larger than seven exceed $n$.

Take $h=i+2$ if $i\le3$ and $h=i-2$ otherwise.
Both $h$ and $(i+h)/2$ are in $[2,6]\cap[0,n]$, so any prime
at least seven dividing $U$ or $V$ occurs at a single position.
Use $C=30$. We have $5^\ell\le T$, whereas $T<2^{126}$ for
$\ell=5$ and $T<2^{83}$ otherwise. Since $5^{36}>2^{83}$ and
$\ell$ is prime, we obtain
\begin{equation}\label{eq:high-range}
 \ell\le31,\qquad M<B_\ell,\qquad
 B_\ell=\begin{cases}2^{129}&\ell=5,\\2^{86}&\ell\ge7.\end{cases}
\end{equation}
See \src{InnerIndex} and \src{InnerHeight}. For $k=10,11$,
Proposition~\ref{prop:oddlimits} leaves only $(k,\ell)=(10,5)$,
$(10,7)$ and $(11,5)$, with $M<2^{49}$ for $k=10$ and
$M<2^{28}$ for $k=11$. Thus \eqref{eq:high-range} holds in
these cases too, as in \src{HighRange}.

\subsection{The projective test}

Suppose that on a set of positions $I$ we have
$X_i=c_i x_i^\ell$ with $c_i,x_i$ positive integers.
For a prime $q>n$ satisfying $\ell\mid q-1$ and $q\nmid c_i$
for $i\in I$, write
\[
 e_q=(q-1)/\ell,\qquad \chi_q(u)=u^{e_q}\pmod q,
\]
including $\chi_q(0)=0$. Define $S_q(c;I)$ by the following
finite test on the projective line over $\Z/q\Z$.
\begin{enumerate}
\item Visit $(z,t)=(1,0)$ and $(z,1)$ for $0\le z<q$.
\item Compute $b_i=\chi_q(c_i^{\ell-1}(z+it))$ for $i\in I$.
Retain the point if the set of nonzero $b_i$ has at most one element.
\end{enumerate}
When $I$ consists of all the positions, abbreviate this set by
$S_q(c)$. It contains the point $(a:d)$ reduced modulo $q$.
Indeed this point exists by primitivity. For its representative
$(z,t)=u(a,d)$, $u\ne0$ modulo $q$, each nonzero entry equals
$\chi_q(u)$ by Fermat's little theorem applied to $c_i x_i$.

Consequently an empty set gives a contradiction. If the only
survivor is $(1:0)$, then $q\mid d$. If the only survivor is
$(-j:1)$ for $0\le j\le n$, then $q\mid X_j$. Since $q>n$ the
prime divides no other term, and therefore $q^\ell\mid X_j$.
This last conclusion also holds when $j\notin I$. For distinct
primes giving the same conclusion we can multiply the divisibilities.

\subsection{The four- and five-term certificates}

For $k=4$, only $2,3$ can divide two or more terms.
Either prime $p$ occurs at most twice. If it occurs only once,
its valuation there is a multiple of $\ell$. If it occurs twice
the gap is $p$, so the lesser of the two valuations is $1$,
and the other is $-1$ modulo $\ell$.
Thus $X_i=c_i x_i^\ell$ with a vector obtained as follows.
Start with all entries one and make two independent choices.
\begin{itemize}
\item For $r=0,1,2,3$ multiply the entries at $r$ and
$r+2\bmod 4$ by $2$ and $2^{\ell-1}$, respectively.
For $r=4$ do nothing.
\item For $s=0,1$ multiply the entries at $3s$ and $3-3s$
by $3$ and $3^{\ell-1}$, respectively. For $s=2$ do nothing.
\end{itemize}
These are the $15$ choices in \src{FourCoeffs} and
\src{FourCertificates}.

For $k=5$, and later for larger $k$, use Lemma~\ref{lem:peak}
directly. For each prime $p<k$ choose $t_p$ independently in
$\{0,\ldots,k\}$, where $k$ denotes absence. Form $c_i$ by
multiplying the powers $p^{v_p(c_i)}$ from \eqref{eq:peak}.
Every actual progression has $X_i=c_i x_i^\ell$ for one of
these choices. For $k=5$ there are $6^2=36$ choices of $(t_2,t_3)$,
including repeated vectors. See \src{PeakCoeffs} and
\src{FiveCertificates}.

For either length, if $\ell\ge17$ and $c_2=c_3=1$, then
$x_2^\ell=X_2\le M<4\cdot2^{67}<17^{17}$. Hence $x_2\le16$.
But $x_3>x_2$ gives
\[
 \frac32>\frac{X_3}{X_2}
   =\left(\frac{x_3}{x_2}\right)^\ell
   \ge (17/16)^{17}>\frac32.
\]
This rules out these vectors without any primes.

\begin{lemma}\label{lem:high-short-table}
For each prime $5\le\ell\le42$ and each of the remaining choices
at $k=4,5$, the projective test gives a contradiction to
\eqref{eq:high-short} using primes at most $751$.
\end{lemma}

\begin{proof}
Here is the full enumeration, with products initialized separately
for each choice. Visit the primes $q\le751$ with $\ell\mid q-1$
in increasing order. All exceed $n$ and are coprime to the
coefficients. With $P_\infty=P_0=\cdots=P_n=1$, perform the
following operations, stopping at the first exclusion.
\begin{enumerate}
\item If $S_q(c)$ is empty, exclude the choice.
\item If $S_q(c)=\{(1:0)\}$, multiply $P_\infty$ by $q$.
Exclude if $P_\infty\ge L_\ell$.
\item If $S_q(c)=\{(-j:1)\}$ for some $0\le j\le n$,
multiply $P_j$ by $q$. Exclude if $P_j^\ell\ge nL_\ell$.
\end{enumerate}
The tests are sufficient because $P_\infty\mid d$ and
$P_j^\ell\mid X_j$. A set giving none of these outcomes requires
no update. The counts below are in the order of the three tests,
followed by the number already excluded by the ratio argument.
Each row refers to one exponent at a time.
\[
\begin{array}{c|c|c|rr}
 & k=4&k=5&\multicolumn{2}{c}{\text{largest prime needed}}\\
 \ell &\text{counts}&\text{counts}& k=4& k=5\\ \hline
 5 &(10,1,4,0)&(26,2,8,0)&751&401\\
 7 &(10,1,4,0)&(28,2,6,0)&337&337\\
 11&(10,1,4,0)&(28,2,6,0)&661&617\\
 13&(10,1,4,0)&(28,2,6,0)&677&599\\
 17\le\ell\le41 &(10,0,4,1)&(26,0,6,4)&
 \multicolumn{2}{c}{\text{least prime }1\bmod\ell}
\end{array}
\]
For example at $k=4,\ell=5,(r,s)=(0,2)$ the vector is
$(2,1,16,1)$. At $q=11,31,41,71,101$ the sole survivor is
$(-2:1)$, and $(11\cdot31\cdot41\cdot71\cdot101)^5>3\cdot2^{100}$.

For a verification using only the primes needed for each exclusion,
\src{FourCertificates} and \src{FiveCertificates} give one list
and one target per choice. They check primality, the congruence
on $q$, distinctness, the point tests, and the product threshold
by kernel evaluation. For four entries it suffices to compare
all pairs except $(b_2,b_3)$, since at least one of $b_0,b_1$
is nonzero. The deductions for actual
progressions are in \src{FourSound}, \src{FourSieve},
\src{FiveSound} and \src{FiveHigh}.
\end{proof}

\subsection{Reduction to distances for six through eleven terms}

Consider the $39$ pairs $(k,\ell)$ remaining in
\eqref{eq:high-range}, with the restrictions already given for
$k=10,11$. We first use all $k$ positions.

\begin{lemma}\label{lem:high-shapes}
Take all choices in \eqref{eq:peak}. If $S_q(c)$ is nonempty
for every prime listed in the corresponding column below, then
either all $c_i=1$, or for some $0\le j\le n$ we have
$c_i=|i-j|$ for every $i\ne j$.
\[
\begin{array}{c|ccccccccc}
 \ell&5&7&11&13&17&19&23&29&31\\ \hline
 q&11&29&23&53&103&191,229&47&59&311
\end{array}
\]
For $(k,\ell)=(6,5)$ also use $q=31$.
\end{lemma}

\begin{proof}
We describe the finite verification in detail. For each column
and length, loop over $t_2,t_3,t_5=0,\ldots,k$, and also
$t_7=0,\ldots,k$ if $k\ge8$. Compute $c$ from
\eqref{eq:peak}. Discard a choice if any of the indicated
tests gives an empty set. For every remaining choice, test
\[
 (\forall i,\ c_i=1)\quad\text{or}\quad
 \bigvee_{j=0}^{n}\ \bigwedge_{\substack{0\le i\le n\\ i\ne j}}
                      (c_i=|i-j|).
\]
The counts of surviving choices before this final test are as follows.
The last exponent column gives the count for each eligible prime in
the indicated interval.
\[
\begin{array}{c|r|rrr|r}
 k&\text{choices per exponent}&5&7&11\le\ell\le31&
       \text{failures}\\ \hline
 6&343&39&27&27&0\\
 7&512&22&20&20&0\\
 8&6561&93&93&93&0\\
 9&10000&54&64&52&0\\
 10&14641&35&43&-&0\\
 11&20736&26&-&-&0
\end{array}
\]
Thus $206762$ choices are examined. Removing duplicates leaves
$k+1$ distinct surviving vectors per pair $(k,\ell)$.

For an efficient way to reproduce the test, change the
representatives to $(1,t)$ and $(0,1)$. In the first chart,
position zero is nonzero. For $1\le i\le n$ precompute the sets
\[
 A_i(g)=\{0\le t<q:\chi_q(1+it)=g\}.
\]
The chart contains a survivor if and only if
\[
 \bigcap_{i=1}^n\left(A_i(0)\cup
            A_i\big(\chi_q(c_0^{\ell-1}c_i)\big)\right)
 \ne\varnothing.
\]
Indeed the required equality at a nonzero
position is $\chi_q(1+it)=\chi_q(c_i)/\chi_q(c_0)$.
The representative $(0,1)$ survives if and only if
$\chi_q(i)=\chi_q(c_1^{\ell-1}c_i)$ for $1\le i\le n$,
since $q\ge k$.

In \src{HighCore} the sets $A_i(g)$ are stored as bit masks.
The formal check only requires that the stored masks contain
every indicated parameter. This suffices because enlarging a set
cannot cause a genuine choice to be discarded.
The implication from an actual progression to acceptance is proved
in \src{HighDirection} and \src{HighAllowed}. The $39$ individual
kernel checks, beginning with \src{High6P5}, are assembled in
\src{HighCover}.
\end{proof}

\begin{lemma}\label{lem:high-distance}
For the same range of parameters, suppose that either
$X_0,\ldots,X_5$ are all $\ell$th powers, or there exists
$0\le j\le n$ such that
\[
 X_i=|i-j|x_i^\ell\qquad(0\le i\le5,\ i\ne j).
\]
Then $M\ge B_\ell$.
\end{lemma}

\begin{proof}
Call the two cases the power case and the distance case.
In the power case with $\ell\ge17$, suppose $M<B_\ell=2^{86}$.
Writing $X_4=x^\ell$ and $X_5=y^\ell$, we have $x\le33$ by
$34^{17}>2^{86}$. Now
\[
 \frac54>\frac{X_5}{X_4}\ge(34/33)^{17}>\frac54,
\]
a contradiction.

For the remaining cases use the following lists of primes.
In the power case use $c_i=1$ at $0\le i\le5$.
In the distance case take $c_i=|i-j|$ on these six positions,
omitting $i=j$ whenever it lies there. Equivalently the omitted
position can be assigned the identically zero character value.
Each prime in the middle column forces $(1:0)$ in the power
case. Each prime in the last column forces $(-j:1)$ in the
distance case, simultaneously for all $0\le j\le10$.
\[
\begingroup
\setlength{\arraycolsep}{4pt}
\begin{array}{c|l|l}
 \ell&\text{power case}&\text{distance case}\\ \hline
 5&11,31,41,61,71,101,131,151,181,191,&11,31,41,61,71\\
  &211,241,251,271,281,311,331,401,421&\\
 7&29,43,71,113,127,197,211,239,281,337,379,421&29,43,71\\
 11&23,67,89,199,331,353,397,419,463,617,661&23,67\\
 13&53,79,131,157,313,443,521,547,599,677,859&53,79\\
 17&\text{ratio argument}&103\\
 19&\text{ratio argument}&191\\
 23&\text{ratio argument}&47\\
 29&\text{ratio argument}&59\\
 31&\text{ratio argument}&311
\end{array}
\endgroup
\]
To check any entry, verify $q>10$ and $\ell\mid q-1$, then
run the two steps of the projective test on the indicated
positions. For every retained point check $t=0$ in the middle
column or $z+jt=0\bmod q$ in the last. The product $P$ of the
primes in each nonempty middle list satisfies $P\ge B_\ell$.
The product $Q$ in each last list satisfies $Q^\ell\ge B_\ell$.
For example in the first row $Q=11\cdot31\cdot41\cdot61\cdot71$
and $2^{129}<Q^5<2^{130}$. The point and product checks are
given in \src{DistanceChecks}.

In the power case $P\mid d$, which implies $M\ge B_\ell$.
In the distance case $Q^\ell\mid X_j$ by isolation, even if
$j>5$. Again $M\ge B_\ell$. This is the deduction in
\src{HighDistance}.
\end{proof}

\begin{proposition}\label{prop:high}
For $4\le k\le11$ the product of a primitive progression of
positive integers with positive difference cannot be an $\ell$th
power for any prime $\ell\ge5$.
\end{proposition}

\begin{proof}
For four and five terms, \eqref{eq:high-short} and
Lemma~\ref{lem:high-short-table} together with the ratio argument
exclude all choices. For the other lengths, after applying
Proposition~\ref{prop:oddlimits} at $k=10,11$, use
\eqref{eq:high-range}. The actual coefficient vector passes
every indicated projective test. Lemma~\ref{lem:high-shapes}
therefore gives one of the two hypotheses of
Lemma~\ref{lem:high-distance}, contradicting $M<B_\ell$.
The corresponding formal conclusions are in \src{FourHigh},
\src{FiveHigh} and \src{HighSound}.
\end{proof}

\section{Short cubes and two maps to a sextic}\label{sec:cubes}
We now take \(\ell=3\) and write \(X_i=c_i x_i^3\) as in
\eqref{eq:peak}. For a modulus \(q\) a row passes the local test if
there exist residues \(A,D\) with \(\gcd(A,D,q)=1\) such that
\[
 A+iD\bmod q\in\{c_i x^3\bmod q:0\le x<q\}
\]
at every index. This test uses all primitive pairs, including those
with \(D\) a nonunit. It can be implemented by intersecting sets of
pairs as in Section~\ref{sec:squares}.

\subsection{Two small cubic equations}
\begin{lemma}\label{lem:two}
For \(m=3,18\) there is no solution of \(x^3+y^3=m z^3\)
in integers with \(\gcd(x,y)=1\) and \(z\ne0\).
\end{lemma}
\begin{proof}
Choose a solution minimizing \(|z|\) for a fixed \(m\). Put
\(S=x+y\). Then \(3\mid S\), and \(6\mid S\) when \(m=18\).
The integer \(N=(x^2-xy+y^2)/3=S^2/3-xy\) is coprime to \(S\)
since \(3\nmid xy\) and every prime dividing \(S\) is prime to \(xy\).
Thus \(N\) is a cube and
\[
 S=t^3\quad(m=3),\qquad S=6t^3\quad(m=18),\qquad t\mid z .
\]
In the Euclidean ring \(\Z[\omega]\), \(\omega^2+\omega+1=0\),
the element
\[
 \eta=\frac{\omega x+\omega^2 y}{1+2\omega}
     =\frac{2x-y}{3}+\frac S3\,\omega
\]
has norm \(N\). A common prime factor of \(\eta,\bar\eta\) would
divide their difference and therefore \(S\), impossible by coprimality.
Consequently \(\eta\) is a cube up to a unit. The coefficient of
\(\omega\) in a cube is \(3rs(r-s)\) for its root \(r+s\omega\),
hence divisible by both 2 and 3. For \(m=3\) we have \(3\mid t\)
so \(3\mid S/3\). For \(m=18\) we have \(2\mid S/3\). The two
coordinates of \(\eta\) are coprime, since they recover \(x,y\) by
integer linear combinations. Multiplying by \(\pm\omega\) or
\(\pm\omega^2\) would destroy the indicated divisibility of the
second coordinate. Absorbing the sign gives \(\eta=(r+s\omega)^3\)
with \(\gcd(r,s)=1\).

For \(m=3\) we obtain \(9rs(r-s)=t^3\). For \(m=18\) we obtain
\(9rs(r-s)=6t^3\), so \(t=3T\) and \(rs(r-s)=18T^3\).
The three factors are pairwise coprime. Reorder and change signs
to write them as \(u,v,w\) with \(u=v+w\) and \(3\mid u\),
changing the sign of \(t\) or \(T\) as needed. In the first case
\(9u,v,w\) are signed cubes, so
\(u=3Z^3,\ v=X^3,\ w=Y^3\) and \(3Z\mid t\).
In the second case \(9\mid u\). If \(v\) or \(w\) is even, the two
summands are a cube and twice a cube, both prime to 3. Their sum
cannot vanish modulo 9, since unit cubes are \(\pm1\bmod 9\).
Thus \(u=18Z^3,\ v=X^3,\ w=Y^3\) with \(Z\mid T\).
In either case \(X,Y\) are coprime and \(0<|Z|<|z|\), a contradiction.
See \src{CubeThree} and \src{CubeEighteen}.
\end{proof}

\subsection{Four and five terms}
Four successive pure cubes are impossible. Indeed if the common
difference were odd, two even cubes two indices apart would give
\(8\mid2d\). Hence all four are odd. Select three consecutive terms
with middle term prime to 3, possible by adjacent coprimality. The
outer terms are coprime because their gcd divides 2. The classical
descent for \(x^3+z^3=2y^3\) excludes this nonconstant progression
of positive cubes. The precise instance used here is
\texttt{QuarticCube.AP.descent} in~\cite{OAI}, applied in
\src{FourCubeReduction}.

For \(k=4,5\) form all \((k+1)^2\) choices in \eqref{eq:peak}
for \(2,3\). Retain the rows passing the test modulo 7, where the
cube residues are \(0,\pm1\). Besides the row of ones the resulting
lists, up to reversal, are
\[
\begin{array}{c|lll}
4&(2,1,4,1)&(36,1,2,3)&(6,1,4,9)\\
5&(2,1,2,1,2)&(1,36,1,2,3)&(9,1,2,3,4).
\end{array}
\]
For the first column the last three terms at length four, or the first
three at length five, give a sum of two positive cubes equal to a
cube. This contradicts Fermat's theorem for exponent three.
In the middle column take the entries with coefficients \(36,1,3\)
in that order. Their index gaps are \(1,2\). Thus
\(2(36x^3)+3w^3=3v^3\), or \(v^3-w^3=3(2x)^3\).
Here \(\gcd(v,w)=1\), since its cube divides the index gap two.
For the last row of length five, the terms at indices \(0,2,4\)
give \(9x^3+4u^3=4z^3\). Thus \(x\) is even and
\(z^3-u^3=18(x/2)^3\), again with coprime bases. Apply
Lemma~\ref{lem:two}. This leaves the single four-term row
\((6,1,4,9)\), treated in Section~\ref{sec:descent}. See
\src{FourCubeCases}, \src{LastCube}, \src{FiveCubic} and \src{FiveFinal}.

\subsection{Six through eleven terms}
For \(6\le k\le11\), use every \(p<k\) in \eqref{eq:peak} and
intersect the tests modulo 7 and 9. There are respectively
\(7,8,9,10,11,12\) distinct surviving rows in order of increasing
\(k\). The finite check in \src{CubeMap} and \src{CubeClass}
is reproduced by the following comparisons. Discard rows beginning
with four ones. In one of the two orders every remaining row satisfies
at least one of
\[
 (c_0,c_2,c_3)=(2,18,1),\qquad (c_0,c_1,c_3)=(3,2,6),\qquad
 (c_{j+1},\ldots,c_{j+4})=(1,2,3,4)
\]
for \(0\le j\le k-5\) in the last alternative. The first two give
\(x_0^3+x_3^3=(3x_2)^3\) and \(x_0^3+x_3^3=x_1^3\), respectively,
both impossible.

In the last alternative let \(E>0\) be the preceding term and
\(D=\pm d\) the oriented difference. The four terms are
\[
 E+D=u^3,\quad E+2D=2v^3,\quad E+3D=3w^3,\quad E+4D=4z^3 .
\]
Thus \(E\) is even, \(u,w\) odd, \(u>v\) and \(w>z\), the last
two inequalities following by dividing the terms by their offsets.
Substitution of \(u^3=9w^3-8z^3\), \(v^3=3w^3-2z^3\) gives
\[
 x=\frac{2vz}{uw},\qquad
 y=\frac{-27w^6+36w^3z^3-16z^6}{(uw)^3},\qquad
 y^2=x^6-3x^3+9 .
\]
Here \(0<x<2\) and \(v_2(x)\ge1\), contradicting
Theorem~\ref{thm:curve} below (\src{CubeOriented}, \src{CubeToCurve}).

\subsection{Twelve through fourteen terms}
Keep indices 3 through 10, writing the selected terms as \(A+id\)
for \(A=a+3d\), \(0\le i<8\). No two indices in the original range
differ by 11 or 13 with one in this window. These primes therefore
contribute no coefficient there. For each \(p=2,3,5,7\) separately,
project the prime-power rows of \eqref{eq:peak} onto these indices
and take the union over the three lengths. The four sets have sizes
\(17,16,10,15\). Take their Cartesian product, multiplying entries
coordinatewise. This enlarges the search to \(40800\) rows, of which
\(40484\) fail modulo 7 and a further \(108\) fail modulo 9.

For each survivor try
\[
 (u,v,h)\in\{(1,0,0),(5,0,2),(9,0,2)\}
 \cup\{(0,j,1):1\le j\le3\}\cup\{(j,0,1):0\le j\le10\}.
\]
Write \(b_i=|u-v-ih|\). Require at every position that \(b_i=0\),
\(b_i=c_i\), or \((b_i,c_i)=(8,1)\), now numbering the coefficients
from zero in the window. Exactly 207 rows fit. The sole exception
\((490,9,4,1,6,25,2,21)\) fails modulo 13
(\src{CubeWindow}, \src{CubeWindowCheck}).

For a fit every \(b_i^2(A+id)\) is a cube. For each
\(q\in\{7,13,19,31,37,43,61\}\), normalize \((A,d)\) modulo \(q\)
to \((z,t)=(1,0)\) or \((z,1)\) with \(0\le z<q\).
All nonzero members of
\[
 \bigl\{(b_i^2(z+it))^{(q-1)/3}\bmod q:0\le i<8\bigr\}
\]
are equal, since normalization multiplies all terms by the same
nonzero scalar. For each of the seventeen triples, looping over the
\(q+1\) pairs shows that equality forces \(hz+(u-v)t=0\bmod q\).
Thus the product of the seven primes divides
\(hA+(u-v)d=ha+(3h+u-v)d>0\). This integer is at most
\(12M<15\cdot2^{24}\) by Section~\ref{sec:weighted}, while the prime
product is larger. This finishes the window argument
(\src{CubePacket}, \src{CubePacketSound}, \src{CubeMid}).

\section{A descent on quadratic polynomials}\label{sec:descent}
The curve and the progression maps come from Bennett, Bruin, Gy\H{o}ry
and Hajdu~\cite[\S5.2]{BBGH}. Their analysis used Chabauty's method.
We only need one residue class. We treat it by halving a polynomial
support and descending on a finite $2$-adic valuation. The argument
here expands the descent recorded in the \href{https://github.com/dawncx0825/JSP-000546/blob/b58a28b7276e8fd635c2f8cbfb987ceeb27322d5/lean/docs/SexticDescent.md}{project notes}.

Put \(F(X)=X^6-3X^3+9\) and write \(v=v_2\), with \(v(0)=+\infty\).

\begin{theorem}\label{thm:curve} If \(x,y\in\mathbf Q\), \(y^2=F(x)\) and \(v(x)\ge 1\), then \(x\in\{0,2\}\).\end{theorem}

\subsection{The sextic field and the small prime ideals}

Write \(P(T)=T^6-3T^3+3\), let \(\beta\) be a root, and put
\(K=\mathbf Q(\beta)\), \(\alpha=\beta^2\), and \(\zeta=\beta^3-2\). Eisenstein's criterion at 3 gives
\([K:\mathbf Q]=6\). We have \(F(\alpha)=0\) for
\(F(X)=X^6-3X^3+9\). Moreover \(\beta^3=1+\alpha^3/3\), so
\(\beta=(1+\alpha^3/3)/\alpha\). Thus \(F\) is the minimal polynomial of \(\alpha\).
The identity \((2\beta^3-3)^2=-3\) rules out real embeddings.

Write \(D_K\) for the field discriminant. The power basis generated by \(\beta\)
has discriminant \(-N_{K/\mathbf Q}(P'(\beta))=-3^{11}\). Indeed,
\(P'(\beta)=3\beta^2(2\beta^3-3)\), \(N(\beta)=3\), and \(N(2\beta^3-3)=27\)
since its square is \(-3\) and the embeddings occur in complex conjugate pairs.
The integral change of basis matrix gives \(|D_K|\le 3^{11}\). Consequently the
Minkowski bound is at most
\[
 \left(\frac4\pi\right)^3 \frac{6!}{6^6}\sqrt{3^{11}} < 14 .
\]
The final inequality follows from \(\pi>3.14\) and \(\sqrt{3^{11}}<421\).
It suffices to show that every prime ideal of norm at most 13 is principal.

For a maximal ideal above 2, let \(x\) denote the reduction of \(\beta\). Then
\(x^6+x^3+1=0\), so \(x\) has order 9. The residue field has size \(2^f\)
with \(1\le f\le6\) since the ideal norm divides \(N((2))=64\).
The divisibility \(9\mid2^f-1\) forces \(f=6\). Thus the ideal equals \((2)\).
In particular the residue classes of \(1,\beta,\ldots,\beta^5\) are linearly
independent over \(\mathbf F_2\), since the same order argument applies to the
subfield generated by \(x\).

At 3, the relation \(P(\beta)=0\) forces every prime above 3 to contain
\(\beta\). Since the norm of \((\beta)\) is 3, this principal ideal is the only
such prime. For residue characteristic \(p\ge5\) the norm bound forces the
residue field to be \(\mathbf F_p\) with \(p\in\{5,7,11,13\}\). The element
\(\beta^3-2\) reduces to a primitive cube root of unity, excluding 5 and 11.

For the remaining primes set
\[
 x_0=\beta,\qquad x_1=\beta^4-2\beta,\qquad x_2=\beta-\beta^4.
\]
All three have cube \(\beta^3\), and so all satisfy \(P\). Define
\[
 g_7(X)=1+X,\qquad g_{13}(X)=(X^3-1)(1+X)+X^2.
\]
Each \(g_p(x_i)\) has norm \(p\). For \(p=7\), evaluate \(P(-1)=7\).
For \(p=13\), use the auxiliary polynomial
\[
 E(T)=T^6-9T^5+36T^4-63T^3+63T^2-36T+21 .
\]
Substituting \(T=g_{13}(X)+1\) gives zero modulo \(P(X)\).
The polynomial \(E\) is Eisenstein at 3, so \(E(T+1)\) is the minimal polynomial
of \(g_{13}(x_i)\), and \(E(1)=13\).

Direct reduction modulo \(P\) gives
\[
 \prod_{i=0}^2g_7(x_i)=1+\beta^3,
 \qquad \prod_{i=0}^2g_{13}(x_i)=5-\beta^3 .
\]
The first product vanishes in any residue field of size 7. Indeed \(x^6=1\)
and \(P(x)=0\) give \(3x^3=4\), hence \(x^3=-1\).
For a residue field of size 13, the equations \(x^{12}=1\) and
\(x^{12}=9x^3-18\) give \(x^3=5\), so the second product vanishes.
In either case one of the factors belongs to the given prime ideal, and its norm
proves equality of the two ideals. This proves that \(\mathcal O_K\) is a PID.

The formal proof is split between \src{SexticDiscr}, \src{SexticTwo}, \src{SexticNorm},
\src{SexticBound} and \src{SexticPID}. Its final statement is \texttt{JSP546.Sextic.pid}.

Three explicit global units will suffice. In addition to \(-1\) take
\[
 \begin{aligned}V&=25-18\beta-16\beta^3+4\beta^4+4\beta^5,\\ W&=25+24\beta+12\beta^2-16\beta^3-14\beta^4-8\beta^5.\end{aligned}
\]
Direct multiplication gives their inverses
\[
 \begin{aligned}V^{-1}&=-215+114\beta+84\beta^2+88\beta^3-100\beta^4-4\beta^5,
 \\ W^{-1}&=-215+72\beta+72\beta^2+88\beta^3+14\beta^4-76\beta^5.\end{aligned}
\]
Thus for \(i,j,k\in\{0,1\}\) the products \(E_{ijk}=(-1)^i V^j W^k\) satisfy
\[
 E_{ijk}\equiv1+2(i+j\beta+k\beta^4)\pmod4.
\]
These eight units are distinct modulo squares. Indeed a square unit congruent to 1 modulo 2 is congruent to 1 modulo 4 since its square root is 1 in the residue field of characteristic two. The powers \(1,\beta,\beta^2,\beta^4\) are linearly independent modulo 2. By Dirichlet's unit theorem the rank is two, and the finite torsion subgroup is cyclic. Thus every unit is one of these eight times a square.

\subsection{Quadratic supports}

Call \(U=uX^2+bX+w\in\mathbf Z[X]\) admissible when \(u,w\) are even, \(b\) is odd, and \(F\) is a square in \(\mathbf Q[X]/(U)\). This includes linear polynomials. Quadratics are separable since their discriminant is odd.

\begin{lemma}\label{lem:curve1} For every admissible \(U\), \(4\mid u\). If in addition \(4\mid w\), then \(r^2=cU(\alpha)\) for some \(r\in K\) and some odd rational unit \(c\in\mathbf Z_{(2)}^\times\).

\end{lemma}\begin{proof} Divide \(U\) by its odd content, which has no effect on either conclusion. We show that \(U(\alpha)\) is a unit times a square in \(\mathcal O_K\). Among identities
\[
 h^2 F-G^2=U H,\qquad h\in\mathcal O_K\setminus\{0\},\
 G,H\in\mathcal O_K[X],
\]
choose one with minimal absolute norm of \(h\). There is at least one by clearing denominators. Evaluating at \(\alpha\) gives \(U(\alpha)(-H(\alpha))=G(\alpha)^2\).

Let \(\pi\) be a prime element dividing both \(U(\alpha)\) and \(H(\alpha)\). It also divides \(G(\alpha)\). If \(\pi\mid h\), work modulo \(\pi\) and divide all three polynomials \(U,G,H\) by \(X-\alpha\), obtaining \(U_1,G_1,H_1\) with \(-G_1^2=U_1H_1\). The polynomial \(U_1\) is nonzero by primitivity and has degree at most one. Hence \(U_1\mid G_1\). Lifting yields \(G=US+\pi G'\) for integral polynomials. Then
\[
 \pi^2((h/\pi)^2F-G'^2)=U(H+2GS-US^2).
\]
By primitivity the right parenthesis is divisible by \(\pi^2\), contradicting minimality. Thus \(\pi\nmid h\). Differentiating the identity and evaluating at \(\alpha\) now gives \(\pi\mid F'(\alpha)\), so \(\pi\mid3\) by \(F'(\alpha)=3\alpha^2(2\alpha^3-3)\), \((2\alpha^3-3)^2=-27\) and \(\alpha^3=3(\beta^3-1)\).

At 3 use \(3=\alpha^3(2-\beta^3)\). If \(l\) is the smallest index with coefficient \(z\) of \(U\) prime to 3, then
\(U(\alpha)=\beta^{2l}(z+\alpha C)\) with \(C\in\mathcal O_K\). The second factor is prime to 3, hence coprime to \(-\beta^{2l}H(\alpha)\). Its product with this element is a square, so the desired assertion follows by unique factorization.

We now have \(U(\alpha)=E_{ijk}R^2\). Modulo 2 the identity forces \(R\equiv\beta\), whence \(R^2\equiv\beta^2\pmod4\). Subtract \(\beta^2\), divide by 2 and reduce modulo 2. Since \(\beta^{-2}\equiv\beta+\beta^4\), we obtain
\[
 (u/2)\beta^2+(b-1)/2+(w/2)(\beta+\beta^4)
    = i+j\beta+k\beta^4.
\]
Independence gives \(4\mid u\). When also \(4\mid w\), one has \(j=k=0\), so \(U(\alpha)\) is a square up to sign. Restoring the odd content \(g\) gives \(c=\pm1/g\) for the original polynomial. \end{proof}

\begin{lemma}\label{lem:curve2} If \(U\) is admissible and \(4\mid w\), there exist an admissible \(B=pX^2+qX+r_0\), an odd rational unit \(m\), and a cubic \(G=aX^3+dX^2+eX+f\in\mathbf Z_{(2)}[X]\) such that
\[
 G^2-F=m U B^2,\qquad G\equiv X^3+1\pmod2.
\]

\end{lemma}\begin{proof} By Lemma~\ref{lem:curve1} write \(r^2=cU(\alpha)\) with \(c\ne0\). Define
\[
 T_0(X)=\tfrac23 X^3-1,
 \qquad T_0(\alpha)=2\beta^3-3 .
\]
Since \(T_0(\alpha)^2=-3\), the pair \((T_0(\alpha)r,-3c)\) gives a second
choice for \((r,c)\).

For either choice solve the homogeneous linear system
\[
 A(\alpha)=r B(\alpha),\qquad
 A,B\in\mathbf Q[X],\quad \deg A\le3,\quad \deg B\le2 .
\]
There are seven unknowns and six equations. Choose a nonzero solution. Both
polynomials are nonzero since \(r\ne0\) and \(\alpha\) has degree six.
The polynomial \(A^2-cUB^2\) vanishes at \(\alpha\), whence
\[
 A^2-cUB^2=\lambda F
\]
for some \(\lambda\in\mathbf Q\). The polynomial \(U\) has a simple root,
so it cannot be a nonzero constant times a square of a rational function.
Thus \(\lambda\ne0\). Use primes to denote the data for the second choice.
In particular \(F\mid A'B-T_0AB'\).

We show that at least one of \(\lambda,\lambda'\) is a square. Suppose both
are nonsquares. The leading coefficient equation forces \(\deg U=2\) and
\(\deg B=\deg B'=2\), since otherwise one of the multipliers is the square
of a cubic coefficient. Write \(U=uT\) with \(T\) monic quadratic. Choose
\(Y\in\mathbf Q[X]\) with \(F\equiv Y^2\pmod T\). The image of \(Y\) is
invertible modulo \(T\) by irreducibility of \(F\). Let \(s\) be the
linear remainder of \(A/Y\) modulo \(T\). Then \(s^2\equiv\lambda\pmod T\).
It has degree one, for a constant remainder would give a rational square
root of \(\lambda\). Thus \(s^2-\lambda\) is a nonzero constant multiple of
\(T\). At the two distinct roots of \(T\), the values of \(s\) are the
opposite square roots of \(\lambda\). This gives
\[
 \operatorname{Res}(T,A)=-\lambda\operatorname{Res}(T,Y).
\]

For clarity, use homogeneous resultants with degrees \(6,3,2,2\) assigned
to \(F,A,B,U\), respectively. This convention also covers a vanishing
cubic coefficient of \(A\). Reducing \(\lambda F=A^2-cUB^2\) first
modulo \(A\), then modulo \(B\), gives
\[
\begin{aligned}
 \lambda^3\operatorname{Res}(F,A)
   &=(-c)^3\operatorname{Res}(U,A)\operatorname{Res}(B,A)^2,\\
 \lambda^2\operatorname{Res}(F,B)&=\operatorname{Res}(B,A)^2 .
\end{aligned}
\]
Since \(\operatorname{Res}(U,A)=u^3\operatorname{Res}(T,A)\), we obtain
\[
 \frac{\operatorname{Res}(F,A)}{\operatorname{Res}(F,B)}
    =c^3u^3\operatorname{Res}(T,Y).
\]
The resultants with first argument \(F\) are ordinary resultants, as \(F\)
is monic. They are nonzero because \(F\) is irreducible. The formula for the
second choice multiplies the right side by \((-3)^3=-27\). On the other
hand \(A'B\equiv T_0AB'\pmod F\) multiplies the left side by
\(\operatorname{Res}(F,T_0)=N(2\beta^3-3)=27\). This is a contradiction.

Choose a solution with \(\lambda=t^2\), and divide by \(t^2\). After scaling
\(B\) to an integral polynomial \(Q\) with nonzero reduction modulo 2, take
the least common positive denominator \(D\) of \(A/t\) and put \(G_1=DA/t\).
In lowest terms we have
\[
 n(G_1^2-D^2 F)=m_1 U Q^2,
 \qquad m_1,n\in\mathbf Z,\quad n\ne0.
\]
Here \(n\) is odd, since the reduction of \(UQ^2\) modulo 2 is nonzero.
If \(D\) were even, \(G_1\) would have nonzero reduction. Its square
could not equal a multiple of \(XQ^2\) over \(\mathbf F_2\), as all its
nonzero terms have even degree. Hence \(D\) is odd. Comparing the odd powers
now gives \(m_1\) odd and \(Q\equiv X\pmod2\), and the even powers give
\(G_1\equiv X^3+1\pmod2\). Take \(G=G_1/D\), \(m=m_1/(nD^2)\), and
rename \(Q\) as \(B\). The identity gives \(F\equiv G^2\pmod B\), proving
admissibility. \end{proof}

\subsection{The infinite descent}

\begin{lemma}\label{lem:curve3} No admissible \(U\) satisfies \(2\le k=v(w)<v(u)\).

\end{lemma}\begin{proof} Take such a polynomial with least \(k\), and apply Lemma~\ref{lem:curve2}. Matching coefficients of \(X,X^5,X^2,X^4\) gives
\[
\begin{aligned}
 2ef&=m(br_0^2+2wqr_0), \\ 2ad&=m(bp^2+2upq),\\
 e^2+2df&=m(ur_0^2+2bqr_0+w(q^2+2pr_0)),\\
 d^2+2ae&=m(wp^2+2bpq+u(q^2+2pr_0)).
\end{aligned}
\]
The first two equations yield \(2e\equiv r_0^2,\ 2d\equiv p^2\pmod8\). Hence \(e^2\equiv r_0^2, d^2\equiv p^2\pmod8\). In the next two equations use \(2r_0\equiv r_0^2\) and \(2p\equiv p^2\pmod8\) for even arguments. This gives
\[
 w\equiv p^2,\qquad u\equiv r_0^2\pmod8.
\]
By Lemma~\ref{lem:curve1} applied to \(B\), \(4\mid p\), forcing \(k\ge3\). Also \(4\mid r_0\).

Set \(j=\min(v(p),v(r_0),k-1)\ge2\). The first two equations give \(v(e),v(d)\ge 2j-1\). Reducing the last two equations modulo \(2^{j+2}\), since \(2j\ge j+2\), yields
\[
 2bqr_0+wq^2\equiv0,\qquad 2bpq+uq^2\equiv0\pmod{2^{j+2}}.
\]
If \(j<k-1\), both \(p,r_0\) are divisible by \(2^{j+1}\), impossible. Hence \(j=k-1\) and these congruences give \(v(r_0)=k-1<v(p)\), contradicting minimality. \end{proof}

\subsection{Starting the descent}

Suppose \(x\notin\{0,2\}\). If \(v(x)\ge2\), take a primitive integral multiple of \(X-x\) in Lemma~\ref{lem:curve3}. It remains to consider \(v(x)=1\). Choose the sign so \(y\equiv3\pmod4\), and put
\[
 G_0=X^3-2X+3,\quad R=4X^2-X-6,\qquad
 h=\frac{x(x-2)}{y+G_0(x)}.
\]
Then \(v(h)=v(x-2)=k\ge2\), because \(G_0(x)\equiv3\pmod4\). We have
\[
 F-G_0^2=X(X-2)R,\qquad y-G_0(x)=hR(x).
\]
It follows that
\[
 F-(G_0+hR)^2=R(X-x)U,\quad
 U=\frac{X(X-2)-2hG_0-h^2R}{X-x}.
\]
The leading coefficient of \(U\) is \(-2h\), its linear coefficient is odd, and the constant coefficient is \(6h(1-h)/x\). Thus a primitive integral multiple is admissible with \(v(w)=k<v(u)=k+1\), contradicting Lemma~\ref{lem:curve3}. This proves Theorem~\ref{thm:curve}.

\subsection{The four-term map}

For the remaining primitive progression of positive integers
\(6u^3,v^3,4w^3,9z^3\) or its reversal, adjacent
terms are coprime, so \(v,z\) are odd. The progression identities give
\[
 u^3=2w^3-3z^3,\qquad v^3=8w^3-9z^3 .
\]
Set
\[
 X=2uw,\qquad D=vz,\qquad Y=16w^6-36w^3z^3+27z^6 .
\]
Direct substitution gives \(Y^2=X^6-3X^3D^3+9D^6\). As \(X/D>0\) is even
at 2, the theorem forces \(X=2D\). Cubing \(uw=vz\) and substituting the
progression identities gives
\[
 (2w^3-9z^3)(w^3-z^3)=0 .
\]
The first factor cannot vanish by the 2-adic valuations. The second cannot
vanish since \(u^3>0\). This excludes the remaining progression (\src{GenusTwo}, \src{SexticClose}).

\subsection{Exact scope of the curve calculation}
The formal statement in \src{SexticStart} and \src{SexticFinal}
uses integers \(U,D,Y\), odd \(D\), and
\(Y^2=(2U)^6-3(2U)^3D^3+9D^6\). Its conclusion is \(U=0\)
or \(U=D\). Dividing by \(D^6\) gives the rational formulation.
Conversely \(v_2(x)\ge1\) permits \(x=2U/D\) with \(D\) odd, and
\(D^3y\) is integral since its square is integral. Thus no assumption
on the denominator of \(y\) has been added. The support calculation
and halving step use \src{SexticSplit} and \src{SexticHalf}.

\section{Conclusion and verification}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
After prime reduction, Proposition~\ref{prop:long} removes
\(n\ge100\) for squares and \(n\ge34\) for odd exponents.
Proposition~\ref{prop:oddlimits} removes all squares with \(34\le n\le99\)
and restricts odd exponents for \(9\le n\le33\). The remaining squares
are impossible by Proposition~\ref{prop:squares}, and every remaining
prime exponent at least five is covered by Proposition~\ref{prop:high}.
For cubes only \(4\le k\le14\) remain. The window in
Section~\ref{sec:cubes} excludes \(12\le k\le14\). For \(4\le k\le11\)
the same section gives either a contradiction or one of the two
progressions mapped to the sextic. Both maps contradict
Theorem~\ref{thm:curve}, as shown above.
\end{proof}

\paragraph{The statement checked in Lean.}
The theorem \texttt{JSP546.erdos\_672} in \src{Erdos672} quantifies over
natural \(a,d,k,\ell,y\) with exactly the hypotheses of
Theorem~\ref{thm:main}. For the
\href{https://github.com/google-deepmind/formal-conjectures/blob/3bc39c3ca064f803f3c959ece04039846e6b3b33/FormalConjectures/ErdosProblems/672.lean}{Formal Conjectures question},
the map \(i\mapsto a+id\) is injective since \(d>0\). Products over the
finite image and the index range agree. The
\href{https://github.com/dawncx0825/JSP-000546/blob/b58a28b7276e8fd635c2f8cbfb987ceeb27322d5/checks/Answer.lean}{finite-set proof}
therefore negates the existential counterexample statement.

\paragraph{Reproducibility.}
The \href{https://github.com/dawncx0825/JSP-000546/blob/dd98d13275dcf6375532dc907b1ec586c449e864/lean/BUILD.md}{build instructions}
pin Lean 4.34.1, mathlib revision \texttt{d13f23b} and the imported
OpenAI sources. A
\href{https://github.com/dawncx0825/JSP-000546/tree/b58a28b7276e8fd635c2f8cbfb987ceeb27322d5/checks}{recorded replay}
of the theorem from an empty Lean kernel environment checked
124,583 reachable declarations. The only axioms were
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
That run used Lean's own kernel and cached compiled dependencies.
The replay checks the formal proof. The separate Python scripts
reproduce selected numerical tables and congruence tests in this
exposition. Their scope is listed in the accompanying README.

\paragraph{Attribution.}
The author directed the work with extensive assistance from OpenAI Codex in exploration, implementation,
checking and drafting. We use the spectral, cyclic and Eisenstein
integer results of~\cite{OAI} and the four-term proof of~\cite{Piscitelli}.
The maps in Sections~\ref{sec:cubes} and~\ref{sec:descent} are due
to~\cite{BBGH}. This supplement describes the argument of~\cite{Lean}.

\end{document}